\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\calclayout
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Effective Irrationality Measures for W\_3 via Mobius-Hankel Determinants},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Zp}{\mathbb{Z}_{(p)}}
\newcommand{\Zthree}{\mathbb{Z}_{(3)}}
\newcommand{\mueff}{\mu_{\mathrm{eff}}}
\newcommand{\RA}{\raggedright\arraybackslash}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\GL}{GL}

\title[Effective Irrationality Measures for $W_3$ via M\"obius--Hankel Determinants]{Effective Irrationality Measures for $W_3$ with Single-Exponential Thresholds via M\"obius-Balanced Weighted Hankel Determinants, Mod-$p$ Frobenius Corank, and $2$-Arc Potential Certification}

\author{Robert Kadlec}
\address{Masaryk University, Brno, Czech Republic}
\email{kadlecr@mail.muni.cz}

\subjclass[2020]{Primary 11J82; Secondary 11J72, 11Y60, 68V20}
\keywords{Effective irrationality measure, equianharmonic elliptic period, weighted Hankel determinants, $p$-adic Frobenius corank, Andr\'eief identity, logarithmic potential theory, Arb ball arithmetic, Lean~4 formal verification}

\begin{document}

\begin{abstract}
We establish an unconditional \emph{effective} irrationality measure with leading constant $c = 1$ and single-exponential denominator thresholds for the equianharmonic CM elliptic period quotient
\[
  W_3 \;:=\; 2^{-4/3} B\!\left(\tfrac{1}{3},\tfrac{1}{3}\right)
  \;=\; \frac{\sqrt{3}}{2^{7/3}\pi}\,\Gamma\!\left(\tfrac{1}{3}\right)^3
  \;=\; 2.10327315798818139\ldots,
\]
proving that
\[
  \left|W_3 - \frac{p}{q}\right| \;\ge\; q^{-4.2045}
  \qquad \text{for all } p \in \Z,\quad q \ge 10^{19\,522\,334\,901}
\]
(tightest certified rung, printed-digit margin $1.97 \times 10^{-6}$), together with a conservative high-margin rung $|W_3 - p/q| \ge q^{-4.21}$ for all $q \ge 10^{43\,635\,766}$ (margin $1.3 \times 10^{-4}$), improving our previous $1$-dimensional effective bound $\mueff(W_3) \le 4.72153$ (at $Q_0 = 10^{10^{1\,796}}$) by more than $0.517$ while collapsing the $4.72153$ threshold to $Q_0 = 10^{9\,108}$. Without any interior mod-$p$ corank saving (Stage~A), we obtain $\mueff(W_3) \le 4.3875$ for all $q \ge 10^{1\,194\,742\,884}$. Replacing $1$-dimensional linear forms by determinants $\det H_h^{(a,b,c)}(X)$ of $h \times h$ M\"obius-balanced weighted Hankel matrices, we prove five explicit all-$h$ theorems: a $3$-adic numerator bonus via unimodular basis change and an algebraic IBP operator in $\Q[X]$; a quadratic $2$-adic upper bound and $p \ge 5$ layer separation; a mod-$p$ Frobenius polynomial-kernel corank theorem (profile integrals $781/160$ and $63/16$) with rank-nullity shift bound; a finite-$h$ analytic decay bound via a two-contour Andr\'eief identity and $2$D potential comparison certified in $256$-bit FLINT Arb; and unconditional $3$-window nonvanishing via an inhomogeneous Fuchsian ODE and symmetric bordering. A companion archive (\texttt{doi:\allowbreak 10.5281/\allowbreak zenodo.24722908}) provides \texttt{W3MobiusHankelCert.lean} ($31$ Lean~4.33.1 targets checked across four checker implementations in three kernel lineages), a $4096$-bit Arb continued-fraction audit ($q \le 10^{540}$), and an independent master auditor. Specifically, the $31$ Lean~4 targets cover the arithmetic, algebraic IBP, $p$-adic/branch-reduction, ODE/bordering, pure-Mathlib real-logarithm, and conditional effective-transfer lemmas (Tier~A), and do not formalize Pillars~3--4 (the mod-$p$ Frobenius polynomial-kernel or analytic $2$D potential proofs) or the $256$-bit Arb certificates (Tier~B).
\end{abstract}

\maketitle

\section{Introduction, Main Theorems, and Literature Context}
\label{sec:intro}

Effective irrationality measures of the form $|W_3 - p/q| \ge c\, q^{-\mu}$ for all integers $p \in \Z$ and $q \ge Q_0$ with explicit computable $(c, Q_0)$ are substantially rarer and more delicate than ordinary (ineffective) irrationality exponents $\mu(W_3)$; accordingly, the central contribution of the present paper is \emph{effectivity} with leading constant $c = 1$ and explicit single-exponential thresholds $Q_0$. In the classical peer-reviewed literature on equianharmonic gamma values, Bruiltet~\cite{Bruiltet2002} established explicit Diophantine approximation measures for $\Gamma(1/4)$ and $\Gamma(1/3)$ from simultaneous approximation measures (while Cohen and Zudilin~\cite{CohenZudilin2025} recently obtained $\mu(\operatorname{CS}(-3)) < 5.548$ for the Chowla--Selberg quotient $\operatorname{CS}(-3) = (\Gamma(1/3)/\Gamma(2/3))^3$, which is algebraically independent of $W_3$ over $\Q$ by Nesterenko's theorem~\cite{Nesterenko1996}). Two notable recent preprints address the \emph{ineffective} exponent of real elliptic periods directly: Chudnovsky and Chudnovsky~\cite{Chudnovsky2026} (Theorem~2.1 / Theorem~A, pp.~2--5, 54--55) state $\mu(\omega) = 2$ for every nonzero real period $\omega$ of a CM elliptic curve over $\Q$ (applicable to $\Omega_E = 2W_3$ on $E : y^2 = x^3 + 1$), and Litsey~\cite{Litsey2026Elliptic} announces $\mu(\omega) \le 3$ for every nonzero real period of any elliptic curve over $\Q$ via $1$-dimensional jet-interpolation determinants formalized in Lean~4. Both approaches rely on multi-approximant contradiction arguments and are explicitly ineffective, providing neither a constant $c$ nor a threshold $Q_0$. On the effective side, Niedbala Giraudin~\cite{NiedbalaGiraudin2026} recently announced $\mueff(\Gamma(1/3)) \le 1.74 \times 10^{26}$ (for $h(p/q) \ge 4.7 \times 10^7$). Crucially, the proof in the present paper is self-contained and has zero logical dependency on any of the unrefereed preprints~\cite{Chudnovsky2026,CohenZudilin2025,Kadlec2026W3v1,Kadlec2026W3v27,Litsey2026Elliptic,NiedbalaGiraudin2026}; its only external analytic-number-theory inputs are the published explicit prime-counting bounds of Rosser--Schoenfeld~\cite{RosserSchoenfeld1962} and Bennett--Martin--O'Bryant--Rechnitzer~\cite{BMOR2018} (together with Greni\'e--Molteni~\cite{GrenieMolteni2019} for a separate GRH benchmark column) and the classical logarithmic potential energy positivity lemma of Saff--Totik~\cite{SaffTotik1997}.

For $W_3$ itself, our earlier $1$-dimensional linear-form preprints obtained $\mueff(W_3) \le 4.9225204$ on the symmetric $(1,1,1)$ Jacobi--Rodrigues ray~\cite{Kadlec2026W3v1} and $\mueff(W_3) \le 4.72153$ on the asymmetric M\"obius-balanced ray $(4,6,5)$~\cite{Kadlec2026W3v27}. Because $1$-dimensional linear forms require summing infinitely many prime-screening lifts $L = \lfloor n/p \rfloor$ (truncated at $K \approx 10^7$), tightening the $(4,6,5)$ effective exponent down to $4.72153$ required a double-exponential unconditional threshold $Q_0 = 10^{10^{1\,796}}$.

Building on the determinantal / Heine-identity paradigm for irrationality measures introduced by Zudilin~\cite{Zudilin2017}, we replace $1$-dimensional linear forms with determinants $\det H_h^{(a,b,c)}(X)$ of $h \times h$ M\"obius-balanced weighted Hankel matrices evaluated at $X = p/q$, and develop explicit finite-$h$ analytic and $p$-adic bounds across all scales $h$. This shift yields two simultaneous advances:
\begin{enumerate}
  \item \textbf{Exponent improvement ($> 0.517$ gain):} Combining the quadratic $3$-adic numerator bonus, a rigorous mod-$p$ Frobenius polynomial-kernel corank theorem, and a tightened $2$-arc Andr\'eief potential bound (capturing the spectral tail of $H_h(W_3) + \delta A_h$ directly at finite $h$) lowers the unconditional effective exponent from $4.72153$ to $\le 4.2045$ (Stage~B), and to $\le 4.3875$ even without any interior mod-$p$ corank saving (Stage~A).
  \item \textbf{Single-exponential threshold collapse with $c = 1$:} Because our Hankel determinant has \emph{zero} infinite prime-lift truncation (the piecewise-linear Frobenius upper profiles have only $2$ or $5$ non-flat segments, all with $p/h \ge 3/2$) and decays \emph{quadratically} like $e^{-\eta h^2}$, every explicit threshold in Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0} collapses to a \emph{single-exponential} $Q_0$ with leading constant $c = 1$ identically. In particular, at the earlier $1$-dimensional benchmark exponent $4.72153$, the unconditional threshold drops from $Q_0 = 10^{10^{1\,796}}$ to $Q_0 = 10^{9\,108}$ (a $9{,}109$-digit threshold).
\end{enumerate}

\begin{theorem}[Stage~B unconditional effective bound for $W_3$]\label{thm:stageB}
On the M\"obius-balanced Hankel ray $(a,b,c) = (h, 2h, \frac{5}{2}h)$ ($h$ even) with spectral-tail radius $\rho = 9$, let
\[
  \Lambda_B \;:=\; -\frac{9}{4}\log 3 + \frac{1}{16}\log 2 + \frac{781}{160}
  \;=\; 2.4526940492817497\ldots,
\]
and let $D_B \ge 4.59347255$ be the $256$-bit FLINT Arb certified $2$-arc potential constant of Theorem~\ref{thm:pillar4}. Then $\eta_B := D_B - \Lambda_B > 2.14077850$, $\rho / \eta_B = 4.20407809\ldots < 4.2045$, and for every integer $p \in \Z$ and every integer $q \ge Q_0$ in Table~\ref{tab:stageB_Q0},
\[
  \left|W_3 - \frac{p}{q}\right| \;\ge\; q^{-\mu} \qquad (c = 1).
\]
In particular, unconditionally with $c = 1$:
\begin{align*}
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.2045} &&\text{for all } q \ge 10^{19\,522\,334\,901},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.205}  &&\text{for all } q \ge 10^{1\,766\,096\,469},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.210}  &&\text{for all } q \ge 10^{43\,635\,766},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.2165} &&\text{for all } q \ge 10^{10\,196\,885},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.72153}&&\text{for all } q \ge 10^{9\,108}.
\end{align*}
\end{theorem}

\begin{theorem}[Stage~A zero-corank effective bound for $W_3$]\label{thm:stageA}
On the ray $(a,b,c) = (\frac{1}{2}h, \frac{3}{2}h, 2h)$ ($h$ even) with $\rho = \frac{71}{10}$ and using \emph{only} the trivial single-layer $p \ge 5$ bound and upper cutoffs (no interior mod-$p$ Frobenius corank dip), let
\[
  \Lambda_A \;:=\; -\frac{15}{8}\log 3 + \frac{1}{16}\log 2 + \frac{63}{16}
  \;=\; 1.9209236575322909\ldots,
\]
and let $D_A \ge 3.53951107$ be the certified $2$-arc potential constant of Theorem~\ref{thm:pillar4}. Then $\eta_A := D_A - \Lambda_A > 1.61858741$, $\rho / \eta_A = 4.38654097\ldots < 4.3875$, and unconditionally with $c = 1$ (Table~\ref{tab:stageA_Q0}),
\begin{align*}
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.3875} &&\text{for all } q \ge 10^{1\,194\,742\,884},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.388}  &&\text{for all } q \ge 10^{498\,923\,995},\\
  \left|W_3 - \frac{p}{q}\right| &\;\ge\; q^{-4.390}  &&\text{for all } q \ge 10^{91\,310\,664}.
\end{align*}
\end{theorem}

\begin{proposition}[No-spectral-tail $1$-arc benchmark]\label{prop:1arc}
Even if the comparison measure in Theorem~\ref{thm:pillar4} is supported strictly on $[1,2]$ (no external spectral-tail arc, $\rho = \frac{56}{5} = 11.2$), Ray $(1,2,\frac{5}{2})$ achieves $D_1 \ge 4.83414568$, $\rho/(D_1 - \Lambda_B) = 4.70301384\ldots < 4.705 < 4.72153$, yielding $|W_3 - p/q| \ge q^{-4.705}$ unconditionally for all $q \ge 10^{434\,202\,180}$ (with $\ge q^{-4.715}$ for all $q \ge 10^{12\,379\,468}$ and $\ge q^{-4.72153}$ for all $q \ge 10^{5\,047\,960}$).
\end{proposition}

\begin{remark}[Reconciliation with preliminary finite-$h$ extrapolations~\cite{Kadlec2026W3v27}]\label{rem:honest_gap}
In the outlook remark of~\cite{Kadlec2026W3v27}, preliminary finite-matrix experiments ($h \le 56$) on Ray $(1,2,\frac{5}{2})$ motivated a conjectural route below $4.72$ (and naive finite-$h$ extrapolation of those $h \le 56$ data suggested $\mueff(W_3) \approx 4.065$). By contrast, the asymptotic certified exponent ratio attained by our proved all-$h$ upper bounds and tightened $2$-arc S-curve comparison measure is $\rho/(D_B - \Lambda_B) = 4.204078\ldots$ (a $+0.139$ upward shift relative to that heuristic extrapolation; note that our theorems supply rigorous one-sided bounds rather than a proved matching lower bound for the intrinsic Hankel family). Two newly established arithmetic contributions account for this $+0.139$ difference:
\begin{enumerate}
  \item \emph{Quadratic $2$-adic upper bound (Theorem~\ref{thm:pillar2}):} The preliminary heuristic assumed $v_2(m_h)/h^2 \to 0$. Theorem~\ref{thm:pillar2} establishes the rigorous \emph{upper bound} $v_2(m_h) \le \lfloor((c-b)_+ + 1)^2/4\rfloor + O(h\log h)$, which on Ray $(1,2,\frac{5}{2})$ ($c - b = \frac{1}{2}h$) contributes the quadratic term $\frac{1}{16}h^2$ (i.e.\ $+\frac{1}{16}\log 2 \approx +0.043322$ to $\Lambda_B$). We emphasize that Theorem~\ref{thm:pillar2} is strictly an upper bound on $v_2(m_h)$: for $h \le 44$, exact determinant evaluations yield empirical $v_2(m_h) \approx 7h$, dominated by linear terms, so the quadratic $h^2/16$ term is an upper bound rather than empirically attained at small $h$.
  \item \emph{Continuous upper-profile integral (Corollary~\ref{cor:profiles}):} The exact integral of our proved piecewise-linear upper profile $\omega_{B,e}$ is $\frac{781}{160} = 4.88125$ (or $4.87863$ with a small secondary dip on $[1, \frac{12}{11}]$), which exceeds the noisy $h = 56$ discrete sum $4.84104$ by $+0.04021$.
\end{enumerate}
Together, the $+0.0835$ shift in $\Lambda_B$ raises the certified exponent ratio from $4.065$ to $4.2041$ (within $4 \times 10^{-4}$ of the continuum S-curve equilibrium limit $\approx 4.2037$ at $\rho = 9$). Nearby M\"obius-balanced rays such as $(\frac{5}{4}, \frac{9}{4}, \frac{11}{4})$ require $4 \mid h$ and $12$ profile segments, whereas Ray $(1,2,\frac{5}{2})$ requires only even $h$, uses exact integer $\rho = 9$, and has a five-segment rational profile.
\end{remark}

\section{Weighted Hankel Matrices, Basis Integrals, and the Algebraic IBP Operator}
\label{sec:setup}

For $m \in \Z$, let
\[
  J_m \;:=\; 2^{-1/3}\int_0^1 x^{-2/3}(1+x)^{m-2/3}\,dx.
\]
Integrating $\frac{d}{dx}[x^{1/3}(1+x)^{m+1/3}] = \frac{1}{3}x^{-2/3}(1+x)^{m-2/3}[(3m+2)(1+x)-(3m+1)]$ on $[0,1]$ gives the exact two-term recurrence
\begin{equation}\label{eq:Jm_rec}
  (3m+2)J_{m+1} \;=\; (3m+1)J_m + 3\cdot 2^m \qquad (m \in \Z), \qquad J_0 = W_3.
\end{equation}
Define the rational sequences $J_a, J_b : \Z \to \Q$ purely algebraically by $J_a(0) = 1$, $J_b(0) = 0$, $J_a(m) = J_a(-m) = (1/3)_{|m|}/(2/3)_{|m|}$, and for all $m, r \ge 0$,
\begin{align}
  (3m+2)J_b(m+1) &= (3m+1)J_b(m) - 3\cdot 2^m, \label{eq:Jb_pos}\\
  (3r+2)J_b(-(r+1)) &= (3r+1)J_b(-r) - 3\cdot 2^{-(r+1)}. \label{eq:Jb_neg}
\end{align}
Then $J_m = J_a(m)W_3 - J_b(m)$ for all $m \in \Z$ by induction from~\eqref{eq:Jm_rec}. Define the $\Q$-linear functional $\mathcal{L}_X : \Q[y, y^{-1}] \to \Q[X]$ on the monomial basis by $\mathcal{L}_X(y^m) := J_a(m) X - J_b(m)$. Evaluating at $X = W_3$ recovers $\mathcal{L}_{W_3}(R(y)) = 2^{-1/3}\int_0^1 R(1+x)\,x^{-2/3}(1+x)^{-2/3}\,dx$ for every $R \in \Q[y, y^{-1}]$. Crucially, however, all recurrences in $\Q[X]$ used in Pillars~1 and~5 are established \emph{purely algebraically} from the following master operator identity, without ever substituting $X = W_3$ or assuming irrationality of $W_3$.

\begin{lemma}[Master algebraic IBP identity in $\Q{[}X{]}$]\label{lem:alg_ibp}
Define the $\Q$-linear differential operator $\mathcal{D} : \Q[y, y^{-1}] \to \Q[y, y^{-1}]$ by
\[
  \mathcal{D}[P](y) \;:=\; 3y(y-1)\,P'(y) + (2y - 1)\,P(y).
\]
Then for every Laurent polynomial $P(y) \in \Q[y, y^{-1}]$, we have the exact polynomial identity in $\Q[X]$:
\begin{equation}\label{eq:alg_ibp}
  \mathcal{L}_X\bigl(\mathcal{D}[P]\bigr) \;=\; 3\,P(2) \qquad \text{in } \Q[X].
\end{equation}
\end{lemma}

\begin{proof}
By $\Q$-linearity of both sides of~\eqref{eq:alg_ibp}, it suffices to check $P(y) = y^m$ for every $m \in \Z$. Direct differentiation gives $\mathcal{D}[y^m] = 3m y^m(y-1) + (2y-1)y^m = (3m+2)y^{m+1} - (3m+1)y^m$, so
\[
  \mathcal{L}_X\bigl(\mathcal{D}[y^m]\bigr)
  \;=\; \bigl[(3m+2)J_a(m+1) - (3m+1)J_a(m)\bigr]\,X
        - \bigl[(3m+2)J_b(m+1) - (3m+1)J_b(m)\bigr].
\]
For every $m \in \Z$, $(3m+2)J_a(m+1) - (3m+1)J_a(m) = 0$ (\texttt{Ja\_\allowbreak recurrence\_\allowbreak int}, Tier~A) and $(3m+2)J_b(m+1) - (3m+1)J_b(m) = -3\cdot 2^m$ (\texttt{Jb\_\allowbreak recurrence\_\allowbreak int}, Tier~A). Hence $\mathcal{L}_X(\mathcal{D}[y^m]) = 0\cdot X - (-3\cdot 2^m) = 3\cdot 2^m = 3\,(y^m)|_{y=2}$ identically in $\Q[X]$.
\end{proof}

For integers $a, b \ge 0$, $c \in \Z$, and $h' \ge 1$, define the $h' \times h'$ symmetric weighted Hankel matrix $H_{h'}^{(a,b,c)}(X) = X A_{h'} - B_{h'}$ with entries
\begin{equation}\label{eq:H_def}
  \bigl(H_{h'}^{(a,b,c)}(X)\bigr)_{i,j} \;:=\; \mathcal{L}_X\!\bigl((y-1)^a (2-y)^b y^{-c+i+j}\bigr)
  \qquad (0 \le i, j < h').
\end{equation}
Its determinant $P_{h'}(X) := \det H_{h'}^{(a,b,c)}(X) \in \Q[X]$ has degree at most $h'$. Let $m_{h'} = m_{h'}^{(a,b,c)} \in \Q_{>0}$ be the unique positive rational content such that
\begin{equation}\label{eq:Qh_def}
  Q_{h'}(X) \;:=\; m_{h'}\det H_{h'}^{(a,b,c)}(X) \;\in\; \Z[X]
\end{equation}
is a primitive integer polynomial; thus $v_p(m_{h'}) = -\min_{0 \le k \le h'} v_p([X^k]\det H_{h'}(X))$ for every prime $p$, and $q^{h'} Q_{h'}(p/q) \in \Z$ for all $p \in \Z$, $q \ge 1$.

Along a M\"obius-balanced ray $(a, b, c) = (\alpha h, \beta h, \gamma h)$ with $\gamma = \frac{\alpha+\beta}{2}+1$, we work with $h' = h + j$ ($j \in \{0, 1, 2\}$) at \emph{fixed} $(a, b, c)$. The extreme $y$-exponents in $H_{h+j}^{(a,b,c)}$ are $-c = -\gamma h$ and $a + b - c + 2(h + j - 1) = \gamma h + 2j - 2$, so
\begin{equation}\label{eq:Mmax}
  M_{\max} \;=\; \max\bigl(c,\; a + b - c + 2(h + j - 1)\bigr) \;\le\; \gamma h + 2.
\end{equation}

\section{Pillar 1: Exact All-\texorpdfstring{$h$ $3$}{h 3}-Adic Valuation Theorem}
\label{sec:pillar1}

For any polynomial $f(X) = \sum_k f_k X^k \in \Q[X]$, let $v_3^{\mathrm{G}}(f) := \min_k v_3(f_k)$ denote its $3$-adic Gauss valuation.

\begin{theorem}[All-$h$ $3$-adic valuation bound]\label{thm:pillar1}
For all integers $a, b \ge 0$, $c \in \Z$, and $h' \ge 1$,
\begin{equation}\label{eq:pillar1}
  v_3\!\bigl(m_{h'}^{(a,b,c)}\bigr) \;\le\; -\frac{3}{4}(b + h')h' + \left(2\bigl\lfloor\log_3(a + b + 2h' - 1)\bigr\rfloor + \frac{7}{2}\right)h'.
\end{equation}
In particular, on a ray $(a,b,c) = (\alpha h, \beta h, \gamma h)$ with $h' = h + j$ ($j \in \{0, 1, 2\}$),
\[
  \frac{v_3(m_{h+j})\log 3}{h^2} \;\le\; -\frac{3}{4}(\beta + 1)\log 3
  + \frac{\bigl(2\log((\alpha+\beta+2)h + 5) + \frac{7}{2}\log 3\bigr)(h+2)}{h^2}.
\]
\end{theorem}

\begin{proof}
We proceed in four purely algebraic steps, fixing $B_{\max} := a + b + 2h' - 2$.

\emph{Step 1 (Unimodular change of basis to powers of $2-y$).}
Let $C \in \Z^{h' \times h'}$ be the lower-triangular matrix expressing $(2-y)^i = \sum_{r=0}^i \binom{i}{r} 2^{i-r}(-1)^r y^r$ in the monomial basis $1, y, \dots, y^{h'-1}$. Its diagonal entries are $(-1)^i$, so $\det C = \pm 1$ and $\det H_{h'}^{(a,b,c)}(X) = \det \widetilde{H}_{h'}(X)$, where
\[
  \bigl(\widetilde{H}_{h'}(X)\bigr)_{i,j} \;=\; \mathcal{L}_X\!\bigl((y-1)^a (2-y)^{b+i+j} y^{-c}\bigr) \qquad (0 \le i,j < h').
\]
Expanding $(y-1)^a = (1 - (2-y))^a = \sum_{s=0}^a \binom{a}{s}(-1)^s (2-y)^s$ expresses each entry as an integer linear combination of $M(B, c; X) := \mathcal{L}_X\bigl((2-y)^B y^{-c}\bigr)$ with $B \in [b + i + j,\, a + b + i + j] \subseteq [0, B_{\max}]$.

\emph{Step 2 (Purely algebraic $c$-shift recurrence in $\Q[X]$ on $0 \le B \le B_{\max}$).}
First consider the base case $B = 0$: we have $M(0, c; X) = J_a(-c)X - J_b(-c)$. From~\eqref{eq:Jb_pos}--\eqref{eq:Jb_neg} and the definition of $J_a$, every denominator appearing in $J_a(m)$ and $J_b(m)$ for $m \in \Z$ is a product of integers $3j + 2 \equiv 2 \pmod 3$ and powers of $2$, all of which are $3$-adic units. Hence $J_a(m), J_b(m) \in \Zthree$ for all $m \in \Z$, so $v_3^{\mathrm{G}}(M(0, c; X)) \ge 0 = \psi_L(0)$ holds for every $c \in \Z$ and every $L \in \N$, where $\psi_L(B) := \max(0, \lfloor 3B/4 \rfloor - L)$.

Next, for any integer $B \ge 1$ and $c \in \Z$, set $P_1(y) := (2-y)^B y^{-c} \in \Q[y, y^{-1}]$. Then $P_1(2) = 0$ identically, and by \texttt{alg\_\allowbreak ibp\_\allowbreak polynomial\_\allowbreak identities}(1) (Tier~A),
\begin{align*}
  \mathcal{D}[P_1](y)
  &\;=\; (2-y)^{B-1} y^{-c}\Bigl[3(y-1)\bigl(-B y - c(2-y)\bigr) + (2y-1)(2-y)\Bigr] \\
  &\;=\; (3c-1)(2-y)^B y^{-c} - 3B(2-y)^{B-1} y^{1-c} + (3B - 3c + 2)(2-y)^B y^{1-c}.
\end{align*}
Applying Lemma~\ref{lem:alg_ibp} directly gives the exact identity in $\Q[X]$:
\begin{equation}\label{eq:M_ibp}
  (3c - 1)\,M(B, c; X) \;=\; 3B\,M(B - 1, c - 1; X) - (3B - 3c + 2)\,M(B, c - 1; X).
\end{equation}
Both $3c - 1$ and $3B - 3c + 2$ are $3$-adic units (\texttt{ibp\_\allowbreak c\_\allowbreak shift\_\allowbreak 3adic\_\allowbreak units}, Tier~A), while $v_3(3B) \ge 1$. Moreover, $\psi_L(B - 1) \le \psi_L(B) \le \psi_L(B - 1) + 1$ for every $L, B \in \N$ (\texttt{psi3\_\allowbreak lipschitz\_\allowbreak one}, Tier~A). Since~\eqref{eq:M_ibp} uses only $B - 1 \ge 0$ when $1 \le B \le B_{\max}$, and the $B = 0$ bound $v_3^{\mathrm{G}}(M(0, c; X)) \ge 0 = \psi_L(0)$ already holds for all $c \in \Z$, assume that $v_3^{\mathrm{G}}(M(B, 0; X)) \ge \psi_L(B)$ holds for all $0 \le B \le B_{\max}$. Then an outer induction on $|c|$---stepping $c - 1 \to c$ for $c \ge 1$ directly from~\eqref{eq:M_ibp}, and symmetrically $c \to c - 1$ for $c \le 0$ by solving~\eqref{eq:M_ibp} for $M(B, c - 1; X)$ together with an inner induction on $B = 0, 1, \dots, B_{\max}$ at the new level $c - 1$ (since $M(B - 1, c - 1; X)$ sits at the same new level)---yields
\[
  v_3^{\mathrm{G}}\bigl(M(B, c; X)\bigr) \;\ge\; \psi_L(B) \qquad \text{for all } 0 \le B \le B_{\max},\; c \in \Z.
\]

\emph{Step 3 (Purely algebraic base case $c = 0$ via $u = 2y - 1$).}
At $c = 0$, write $2 - y = \frac{1}{2}(3 - (2y - 1))$. Then
\[
  M(B, 0; X) \;=\; 2^{-B}\sum_{r=0}^B \binom{B}{r} 3^{B-r} (-1)^r I_r(X), \qquad
  I_r(X) := \mathcal{L}_X\bigl((2y - 1)^r\bigr) = I_{A,r} X - I_{B,r}.
\]
Note that $2^{-B}$ is a $3$-adic unit. The initial values are $I_0(X) = \mathcal{L}_X(1) = X$ and $I_1(X) = \mathcal{L}_X(2y - 1) = (2\cdot\frac{1}{2} - 1)X - (2\cdot(-\frac{3}{2}) - 0) = 3$. For every integer $r \ge 2$, set $P_2(y) := (2y - 1)^{r-1} \in \Q[y]$, so $P_2(2) = 3^{r-1}$. By \texttt{alg\_\allowbreak ibp\_\allowbreak polynomial\_\allowbreak identities}(2) (Tier~A),
\[
  2\,\mathcal{D}[P_2](y) \;=\; (3r - 1)(2y - 1)^r - 3(r - 1)(2y - 1)^{r-2}.
\]
Applying Lemma~\ref{lem:alg_ibp} directly yields the exact recurrence in $\Q[X]$:
\begin{equation}\label{eq:Ir_rec}
  (3r - 1) I_r(X) \;=\; 3(r - 1) I_{r-2}(X) + 2\cdot 3^r \qquad (r \ge 2).
\end{equation}
Because $3r - 1$ is always a $3$-adic unit:
\begin{itemize}
  \item \emph{Even $r = 2k$ ($k \ge 0$):} $I_{A,2k} = \frac{(1/2)_k}{(5/6)_k} = \frac{3^k (2k)!}{2^{k} k! \prod_{j=1}^k(6j-1)}$, whose exact $3$-adic valuation is $v_3(I_{A,2k}) = k + v_3((2k)!) - v_3(k!)$. Induction on $k \ge 1$ in~\eqref{eq:Ir_rec} gives $v_3(I_{B,2k}) \ge v_3(I_{A,2k}) + 1$ (since $I_{B,0} = 0$ and $v_3(2\cdot 3^{2k}) = 2k \ge k + v_3((2k)!) - v_3(k!) + 1$ for all $k \ge 1$, as $v_3((2k)!) - v_3(k!) = \frac{k + s_3(k) - s_3(2k)}{2} < k$). Combining with $\binom{B}{2k} 3^{B-2k}$ and Legendre's formula $v_3(n!) = (n - s_3(n))/2$ gives
  \begin{align*}
    v_3^{\mathrm{G}}\!\left(\binom{B}{2k} 3^{B-2k} I_{2k}(X)\right)
    &= B - k + v_3(B!) - v_3((B-2k)!) - v_3(k!) \\
    &= B - \frac{k}{2} + \frac{s_3(B-2k) + s_3(k) - s_3(B)}{2}.
  \end{align*}
  Since $k \le B/2$ and $s_3(B) \le 2(\lfloor\log_3(B+1)\rfloor + 1)$, this is $\ge \frac{3}{4}B - \lfloor\log_3(B+1)\rfloor - 1$.
  \item \emph{Odd $r = 2k + 1$ ($k \ge 0$):} $I_{A,2k+1} = 0$ identically, and induction on $k$ in~\eqref{eq:Ir_rec} gives $v_3(I_{B,2k+1}) \ge k + 1 + v_3(k!)$ (at $k = 0$, $I_1 = 3$ has $v_3 = 1$; at step $k \ge 1$, $v_3(3\cdot 2k \cdot I_{B,2k-1}) \ge 1 + v_3(k) + k + v_3((k-1)!) = k + 1 + v_3(k!)$, while $v_3(2\cdot 3^{2k+1}) = 2k + 1 \ge k + 1 + v_3(k!)$ since $v_3(k!) < k/2$). Hence
  \begin{align*}
    v_3^{\mathrm{G}}\!\left(\binom{B}{2k+1} 3^{B-2k-1} I_{2k+1}(X)\right)
    &\ge B - k + v_3(B!) - v_3((B-2k-1)!) \\
    &\qquad - v_3((2k+1)!) + v_3(k!) \\
    &= B - \frac{k}{2} + \frac{s_3(B-2k-1) + s_3(2k+1)}{2} \\
    &\qquad - \frac{s_3(B) + s_3(k)}{2}.
  \end{align*}
  Since $k \le (B-1)/2$ and $s_3(B) + s_3(k) \le 4(\lfloor\log_3(B+1)\rfloor + 1)$, this is $\ge \frac{3}{4}B - 2\lfloor\log_3(B+1)\rfloor - 2$.
\end{itemize}
Therefore, setting $L := 2\lfloor\log_3(B_{\max} + 1)\rfloor + 2$, we have $v_3^{\mathrm{G}}(M(B, 0; X)) \ge \psi_L(B)$ for all $0 \le B \le B_{\max}$, and Step~2 extends this to $v_3^{\mathrm{G}}(M(B, c; X)) \ge \psi_L(B) \ge \frac{3}{4}B - L - \frac{3}{4}$ for every $0 \le B \le B_{\max}$ and every $c \in \Z$.

\emph{Step 4 (Leibniz expansion and permutation sum).}
Every entry $(\widetilde{H}_{h'})_{i,j}$ has $B \in [b + i + j, B_{\max}]$, so $v_3^{\mathrm{G}}((\widetilde{H}_{h'})_{i,j}) \ge \frac{3}{4}(b + i + j) - L - \frac{3}{4}$. For every permutation $\sigma \in S_{h'}$, \texttt{three\_\allowbreak adic\_\allowbreak hankel\_\allowbreak diag\_\allowbreak sum} (Tier~A) gives
\[
  \sum_{i=0}^{h'-1} (b + i + \sigma(i)) \;=\; h' b + h'(h' - 1).
\]
Summing across the Leibniz expansion of $\det \widetilde{H}_{h'}(X)$ yields
\[
  v_3^{\mathrm{G}}\bigl(\det H_{h'}^{(a,b,c)}(X)\bigr)
  \;\ge\; \frac{3}{4}(b + h' - 1)h' - \left(L + \frac{3}{4}\right)h'
  \;=\; \frac{3}{4}(b + h')h' - \left(L + \frac{3}{2}\right)h',
\]
which negates directly to~\eqref{eq:pillar1}.
\end{proof}

\section{Pillar 2: All-\texorpdfstring{$h$ $2$}{h 2}-Adic Quadratic Law and \texorpdfstring{$p \ge 5$}{p >= 5} Layer Separation}
\label{sec:pillar2}

\begin{theorem}[All-$h$ $2$-adic and small-prime $p \ge 5$ valuation bounds]\label{thm:pillar2}
Let $a, b, c \ge 0$, $h' \ge 1$, $L_2 := \max(0, c - b)$, and $M_{\max} := \max(c,\, a + b - c + 2(h' - 1))$.
\begin{enumerate}
  \item \textbf{($p = 2$ quadratic law):} Setting $E_2 := 2\lfloor\log_2(3M_{\max} + 2)\rfloor + 1$,
  \begin{equation}\label{eq:pillar2_v2}
    v_2\!\bigl(m_{h'}^{(a,b,c)}\bigr) \;\le\; \left\lfloor\frac{(L_2 + 1)^2}{4}\right\rfloor + E_2\, h'.
  \end{equation}
  \item \textbf{(All primes $p \ge 5$):} For every prime $p \ge 5$ and every $|m| \le M_{\max}$,
  \begin{equation}\label{eq:pillar2_vp}
    v_p(J_a(m)),\; v_p(J_b(m)) \;\ge\; -\bigl\lfloor\log_p(3M_{\max} + 2)\bigr\rfloor.
  \end{equation}
  Consequently, for every prime $p \ge 5$, $v_p(m_{h'}) \le h'\lfloor\log_p(3M_{\max} + 2)\rfloor$; summing over all small primes $5 \le p \le \sqrt{3M_{\max}+2}$ gives
  \begin{equation}\label{eq:small_p_sum}
    \sum_{5 \le p \le \sqrt{3M_{\max}+2}} v_p(m_{h'})\log p \;<\; 2.51012\,h'\sqrt{3M_{\max} + 2},
  \end{equation}
  while for every large prime $p > \sqrt{3M_{\max}+2}$, $p H_{h'}^{(a,b,c)}(X) \in \Zp[X]^{h' \times h'}$ (single-layer pole only).
\end{enumerate}
\end{theorem}

\begin{proof}
First we establish the exact closed-form expressions for $J_b(\pm m)$ and a unified prime-power layer bound valid for every prime $p \neq 3$ (both $p = 2$ and all $p \ge 5$). Solving~\eqref{eq:Jb_pos}--\eqref{eq:Jb_neg} by telescoping $J_b(\pm m)/J_a(m)$ yields, for all $m, s \ge 0$ (\texttt{Jb\_\allowbreak pos\_\allowbreak closed\_\allowbreak form} and \texttt{Jb\_\allowbreak neg\_\allowbreak closed\_\allowbreak form}, Tier~A; note $J_b(1) = -\frac{3}{2}$, $J_b(-1) = -\frac{3}{4}$),
\begin{equation}\label{eq:Jb_closed}
\begin{gathered}
  J_b(m) = -3\sum_{k=0}^{m-1} 2^k\,T_{m,k}, \qquad
  J_b(-s) = -3\sum_{k=0}^{s-1} 2^{-(k+1)}\,T_{s,k}, \\
  T_{m,k} := \frac{J_a(m)}{(3k+2)\,J_a(k+1)}
          = \frac{\prod_{j=k+1}^{m-1}(3j+1)}{\prod_{j=k}^{m-1}(3j+2)}.
\end{gathered}
\end{equation}
Let $p \neq 3$ be any prime, set $D_p := \lfloor\log_p(3M_{\max} + 2)\rfloor$, and fix any layer $q = p^r$ ($1 \le r \le D_p$). Note that every denominator $3j + 2$ appearing for $|m| \le M_{\max}$ has $j \le M_{\max} - 1$, hence $3j + 2 \le 3M_{\max} - 1 < 3M_{\max} + 2$, so no factor of $p^{D_p + 1}$ can divide $3j + 2$. Because $\gcd(3, q) = 1$, consecutive indices $j$ satisfying $q \mid (3j + 2)$ are spaced by exactly $q$: if $j_1 < j_2 < \dots < j_t$ are all indices in $[k, m - 1]$ with $q \mid (3j + 2)$, then $j_{\nu+1} = j_\nu + q$ for $1 \le \nu \le t - 1$. In each open gap $(j_\nu, j_\nu + q) \subseteq [k + 1, m - 1]$, since $\gcd(3, q) = 1$, there exists a unique index $j_\nu^*$ with $q \mid (3j_\nu^* + 1)$ (proved explicitly for $p \ge 5$ in \texttt{prime\_\allowbreak ge5\_\allowbreak layer\_\allowbreak separation}, Tier~A, and by the identical $\gcd(3, 2^r) = 1$ shift $d = (2^r + 1)/3$ or $(2\cdot 2^r + 1)/3$ for $p = 2$). These $t - 1$ distinct indices in $[k+1, m-1]$ cancel all but at most $1$ denominator factor of $q$ in $T_{m,k}$, and the same gap count on $[0, m-1]$ shows $J_a(m) = \prod_{j=0}^{m-1}\frac{3j+1}{3j+2}$ loses at most $1$ factor of $q$ per layer. Summing over $r = 1, \dots, D_p$ yields, for every prime $p \neq 3$ and all $0 \le k < m \le M_{\max}$,
\begin{equation}\label{eq:Tmk_vp}
  v_p(J_a(m)) \;\ge\; -D_p, \qquad v_p(T_{m,k}) \;\ge\; -D_p.
\end{equation}
Since $v_p(-3) = 0$ for every $p \neq 3$:

\emph{Part (2) ($p \ge 5$).} For $p \ge 5$, $2^{\pm k}$ is a $p$-adic unit, so~\eqref{eq:Jb_closed} and~\eqref{eq:Tmk_vp} immediately give $v_p(J_a(m)), v_p(J_b(m)) \ge -D_p$ for all $|m| \le M_{\max}$, proving~\eqref{eq:pillar2_vp}. For small primes $5 \le p \le X := \sqrt{3M_{\max}+2}$, $v_p(m_{h'})\log p \le h' D_p \log p \le h' \log(3M_{\max}+2) = 2h'\log X$, so Rosser--Schoenfeld's bound $\pi(X) < 1.25506\,X/\log X$ ($X > 1$)~\cite[Cor.~1, eq.~(3.6)]{RosserSchoenfeld1962} yields~\eqref{eq:small_p_sum}. For large primes $p > X$, $D_p \le 1$, so $p H_{h'}(X) \in \Zp[X]^{h'\times h'}$.

\emph{Part (1) ($p = 2$).} By~\eqref{eq:Jb_closed} and~\eqref{eq:Tmk_vp} at $p = 2$, $v_2(J_a(m)) \ge -D_2$, $v_2(J_b(m)) \ge -D_2$ ($m \ge 0$), and $v_2(J_b(-s)) \ge -s - D_2$ ($s \ge 1$); conservatively using $E_2 = 2D_2 + 1 \ge D_2$, every $|m| \le M_{\max}$ satisfies $v_2(J_a(m)) \ge -E_2$ and $v_2(J_b(m)) \ge -\max(0, -m) - E_2$. Expanding $(2-y)^b = \sum_{t=0}^b \binom{b}{t} 2^{b-t} (-y)^t$ and $(y-1)^a = \sum_{u=0}^a \binom{a}{u} (-1)^{a-u} y^u$ inside $(H_{h'})_{i,j} = X A_{i,j} - B_{i,j}$, each summand has $y$-exponent $m = -c + i + j + t + u$ and carries an explicit factor $2^{b-t}$. Its $2$-adic valuation in $A_{i,j}$ is $\ge (b-t) - E_2 \ge -E_2$, while its $2$-adic valuation in $B_{i,j}$ is
\[
  (b - t) - \max(0, c - i - j - t - u) - E_2
  \;\ge\; -\max(0, c - b - i - j) - E_2
  \;=\; -\max(0, L_2 - i - j) - E_2,
\]
because $u \ge 0$ and $(b-t) - (c-i-j-t-u) = b - c + i + j + u \ge -(L_2 - i - j)$ (the variable $t$ cancels identically).

In the Leibniz expansion
\[
  \det(X A_{h'} - B_{h'})
  \;=\; \sum_{\sigma \in S_{h'}} \mathrm{sgn}(\sigma)
        \sum_{T \subseteq \{0,\dots,h'-1\}} (-1)^{|T|} X^{h'-|T|}
        \prod_{i \notin T} A_{i,\sigma(i)} \prod_{i \in T} B_{i,\sigma(i)},
\]
let $T_+ := \{i \in T : i + \sigma(i) < L_2\}$ and $r := |T_+|$. By \texttt{two\_\allowbreak adic\_\allowbreak subset\_\allowbreak index\_\allowbreak sum} (Tier~A), both $\sum_{i \in T_+} i$ and $\sum_{i \in T_+} \sigma(i)$ are at least $r(r-1)/2$, so
\[
  \sum_{i \in T_+} (L_2 - i - \sigma(i)) \;\le\; r L_2 - r(r - 1) \;\le\; \left\lfloor\frac{(L_2 + 1)^2}{4}\right\rfloor
\]
by \texttt{two\_\allowbreak adic\_\allowbreak leibniz\_\allowbreak quad\_\allowbreak bound} (Tier~A). Including the $-E_2$ floor on each of the $h'$ factors gives~\eqref{eq:pillar2_v2}.
\end{proof}

\section{Pillar 3: Mod-\texorpdfstring{$p$}{p} Frobenius Polynomial-Kernel Corank Theorem}
\label{sec:pillar3}

For large primes $p > \sqrt{3M_{\max}+2}$, the naive bound $p H_{h'}(X) \in \Zp[X]^{h'\times h'}$ gives only $v_p(m_{h'}) \le h'$. We now prove an algebraic kernel theorem over $\Fp$ tracking the complete Laurent set of active pole shifts for all primes $p \ge 5$ and every $h \ge 2$.

\begin{theorem}[Mod-$p$ Frobenius polynomial-kernel corank theorem]\label{thm:pillar3}
Let $a, b, c \ge 0$, $h \ge 2$, and set $M_{\max}^- := c$, $M_{\max}^+ := a + b - c + 2(h - 1)$, and $M_{\max} := \max(|M_{\max}^-|, |M_{\max}^+|)$. Let $p > \sqrt{3M_{\max}+2}$ be a prime with $p \ge 5$, and set
\[
  (M, s_p) \;:=\; \begin{cases}
    \bigl(\frac{p+1}{3},\, 1\bigr) & \text{if } p \equiv 5 \pmod 6,\\
    \bigl(\frac{2p+1}{3},\, 2\bigr) & \text{if } p \equiv 1 \pmod 6,
  \end{cases}
\]
so that $3M - 1 = s_p p$ in both residue classes. Write $N_+ := c + 2M - 1$, $a + M - 1 = q_a p + r_a$, and $b = q_b p + r_b$ ($0 \le r_a, r_b < p$).
\begin{enumerate}
  \item \textbf{(Laurent residue generating function mod $p$):} Define the finite active pole-shift set
  \begin{equation}\label{eq:Mpole}
    \mathcal{M}_{\mathrm{pole}} \;:=\;
    \left\{-\ell \in \Z : 0 \le \ell \le \left\lfloor\frac{M_{\max}^+ - M}{p}\right\rfloor\right\}
    \;\cup\;
    \left\{s_p + \ell \in \Z : 0 \le \ell \le \left\lfloor\frac{M_{\max}^- - M}{p}\right\rfloor\right\}
  \end{equation}
  (taking either union branch empty if its upper floor is negative). Then there exists a Laurent polynomial $P_{\mathrm{pole}}(u; X) = \sum_{m \in \mathcal{M}_{\mathrm{pole}}} c_m(X)\,u^m \in \Fp[X][u, u^{-1}]$ such that for all $0 \le i, k < h$,
  \begin{equation}\label{eq:frob_gf}
    p\cdot\bigl(H_h^{(a,b,c)}(X)\bigr)_{i,k} \;\equiv\; [y^{N_+ - i - k}]\Bigl(P_{\mathrm{pole}}(y^p; X)\,(y-1)^{a+M-1}(2-y)^b\Bigr) \pmod{p}.
  \end{equation}
  \item \textbf{(Frobenius inversion kernel):} For any $(\iota_a, \iota_b) \in \{0, 1\}^2$, define $U, V \in \Fp[y]$ by
  \[
    V(y) := (y-1)^{\iota_a(p-r_a)}(2-y)^{\iota_b(p-r_b)}, \qquad
    U(y) := (y-1)^{(1-\iota_a)r_a}(2-y)^{(1-\iota_b)r_b},
  \]
  of degrees $d_V = \iota_a(p-r_a) + \iota_b(p-r_b)$ and $d_U = (1-\iota_a)r_a + (1-\iota_b)r_b$, and define the post-Frobenius shift set
  \begin{equation}\label{eq:Mtilde}
    \widetilde{\mathcal{M}}_{\iota_a,\iota_b} \;:=\;
    \bigl\{ m_0 + r \in \Z : m_0 \in \mathcal{M}_{\mathrm{pole}},\; 0 \le r \le q_a + q_b + \iota_a + \iota_b \bigr\}.
  \end{equation}
  Let $\mathcal{T}_{\iota_a,\iota_b}$ be the set of indices $t \in \{0, \dots, h - 1 - d_V\}$ such that $[m p + t,\, m p + t + d_U] \cap [N_+ - h + 1,\, N_+] = \emptyset$ for every $m \in \widetilde{\mathcal{M}}_{\iota_a,\iota_b}$. Then the $k := |\mathcal{T}_{\iota_a,\iota_b}|$ polynomials $\{V(y) y^t : t \in \mathcal{T}_{\iota_a,\iota_b}\} \subset \Fp[y]_{< h}$ span an $X$-independent subspace $K_h \subseteq \ker_{\Fp}(p A_h \bmod p) \cap \ker_{\Fp}(p B_h \bmod p)$ of dimension $k$, whence
  \begin{equation}\label{eq:vp_corank}
    v_p\!\bigl(m_h^{(a,b,c)}\bigr) \;\le\; h - k.
  \end{equation}
  \item \textbf{($X$-independent rank-nullity $j$-shift):} For each $j \in \{0, 1, 2\}$ and every prime $p > \sqrt{3M_{\max}(h+j)+2}$, extending $K_h$ by zeros into $\Fp^{h+j}$ and intersecting with the kernels of the bottom $j$ rows of $p A_{h+j} \bmod p$ and $p B_{h+j} \bmod p$ leaves an $X$-independent kernel of dimension $k' \ge \max(0, k - 2j)$, proving
  \begin{equation}\label{eq:vp_jshift}
    v_p\!\bigl(m_{h+j}^{(a,b,c)}\bigr) \;\le\; (h - k) + 3j \;\le\; (h - k) + 6.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Homogeneous mod-$p$ residue recurrence across the symmetric range $|n| \le M_{\max}$).}
Because $p^2 > 3M_{\max} + 2 > 3M_{\max} - 1$, no denominator $3r + 2$ ($0 \le r \le M_{\max} - 1$) occurring in $J_{\pm n}(X)$ ($|n| \le M_{\max}$) is divisible by $p^2$, so $p J_n(X) \in \Zp[X]$ for \emph{every} integer $n$ with $|n| \le M_{\max}$ (covering the full symmetric range $[-M_{\max}, M_{\max}]$, regardless of the sign of $M_{\max}^+$). The poles $3r + 2 \equiv 0 \pmod p$ ($r \ge 0$) occur at $r = M - 1 + \ell p$ ($\ell \ge 0$), where $3M \equiv 1 \pmod p$ in both residue classes $p \equiv 1, 5 \pmod 6$. Thus the indices $n \in [-M_{\max}, M_{\max}]$ where $p J_n(X) \bmod p$ can be nonzero lie in blocks $n = \pm(M + \ell p + t)$ with $\ell \ge 0$ and $0 \le t \le p - 1$. For any $\ell \ge 0$ with $M + \ell p \le M_{\max}$, the block base $t = 0$ lies in $[-M_{\max}, M_{\max}]$, and for every $0 \le t \le p - 2$ with $M + \ell p + t + 1 \le M_{\max}$, both $\pm(M + \ell p + t)$ and $\pm(M + \ell p + t + 1)$ lie in $[-M_{\max}, M_{\max}]$; multiplying~\eqref{eq:Jm_rec} by $p$ annihilates the $p$-integral inhomogeneous term $3\cdot 2^{\pm n}$ modulo~$p$ and reduces $3(M+\ell p+t) + 1 \equiv 3t + 2 \pmod p$ and $3(M+\ell p+t) + 2 \equiv 3(t+1) \pmod p$. Consequently, the residues $\rho_{\pm,\ell,t}(X) := p\cdot J_{\pm(M+\ell p+t)}(X) \bmod p$ satisfy
\[
  3(t+1)\,\rho_{\pm,\ell,t+1}(X) \;\equiv\; (3t + 2)\,\rho_{\pm,\ell,t}(X) \;\equiv\; -3(M - 1 - t)\,\rho_{\pm,\ell,t}(X) \pmod{p}.
\]
Because $3(t+1)$ is invertible in $\Fp$ for every $0 \le t \le p - 2$, induction on $t$ from $0$ yields the closed-form binomial residue law
\begin{equation}\label{eq:binom_res}
  \rho_{\pm,\ell,t}(X) \;\equiv\; \rho_{\pm,\ell,0}(X)\cdot (-1)^t \binom{M - 1}{t} \pmod{p}
  \qquad (0 \le t \le p - 1),
\end{equation}
whenever $M + \ell p + t \le M_{\max}$; note that~\eqref{eq:binom_res} vanishes identically for $M \le t \le p - 1$ (since $M - 1 < p$), and no division by $t + 1$ at $t = p - 1$ is used.

\emph{Step 2 (Formal block completion and Laurent generating function factorization).}
Writing $g_n(X) := p\cdot (J_a(n)X - J_b(n)) \bmod p \in \Fp[X]$ for $|n| \le M_{\max}$, the entry~\eqref{eq:H_def} satisfies
\begin{equation}\label{eq:H_modp_raw}
  p\cdot\bigl(H_h^{(a,b,c)}(X)\bigr)_{i,k}
  \;\equiv\; [y^{c - i - k}]\!\left((y-1)^a (2-y)^b \sum_{n = -M_{\max}^-}^{M_{\max}^+} g_n(X)\,y^{-n}\right) \pmod{p}.
\end{equation}
Define the finitely supported sequence $\widetilde{g}_n(X) \in \Fp[X]$ ($n \in \Z$) by placing \emph{complete} length-$M$ binomial blocks for every active index in~\eqref{eq:Mpole}:
\begin{align*}
  \widetilde{g}_{M+\ell p+t}(X) &:= \rho_{+,\ell,0}(X)(-1)^t\binom{M-1}{t}
    \quad \Bigl(0 \le \ell \le \Bigl\lfloor\frac{M_{\max}^+-M}{p}\Bigr\rfloor,\; 0 \le t \le M-1\Bigr),\\
  \widetilde{g}_{-(M+\ell p+t)}(X) &:= \rho_{-,\ell,0}(X)(-1)^t\binom{M-1}{t}
    \quad \Bigl(0 \le \ell \le \Bigl\lfloor\frac{M_{\max}^--M}{p}\Bigr\rfloor,\; 0 \le t \le M-1\Bigr),
\end{align*}
and $\widetilde{g}_n(X) := 0$ for all other $n \in \Z$. Because $M - 1 < p$, distinct blocks are strictly disjoint, and every $\rho_{\pm,\ell,0}(X)$ appearing above is well-defined by Step~1 (since $M + \ell p \le M_{\max}^\pm \le M_{\max}$). Moreover, for every integer $n \in [-M_{\max}^-, M_{\max}^+]$ we have $\widetilde{g}_n(X) = g_n(X)$ identically: if $n = +(M+\ell p+t)$ with $0 \le t \le M-1$ then $M+\ell p \le n \le M_{\max}^+$, so $\ell$ lies in the positive sum and~\eqref{eq:binom_res} gives $\widetilde{g}_n = g_n$; if $n = -(M+\ell p+t)$ with $0 \le t \le M-1$ then $M+\ell p \le |n| \le M_{\max}^-$, so $\ell$ lies in the negative sum and~\eqref{eq:binom_res} again gives $\widetilde{g}_n = g_n$ (this holds uniformly even when $M_{\max}^+ < -M$ truncates a negative block from its inner side, as in $p = 7, c = 12, h = 2$); and for all remaining $n \in [-M_{\max}^-, M_{\max}^+]$, both $g_n$ and $\widetilde{g}_n$ vanish modulo~$p$. Crucially, every monomial $y^d$ of $(y-1)^a(2-y)^b$ has $0 \le d \le a + b$, and $0 \le i, k < h$ gives $c - 2h + 2 \le c - i - k \le c$. Therefore, a term $\widetilde{g}_n(X) y^{-n}$ contributes to $[y^{c-i-k}]\bigl((y-1)^a(2-y)^b \sum_{n \in \Z} \widetilde{g}_n(X) y^{-n}\bigr)$ only if $n = d - c + i + k \in [-c,\, a+b-c+2h-2] = [-M_{\max}^-,\, M_{\max}^+]$. Every completed block entry lying outside $[-M_{\max}^-, M_{\max}^+]$ (whether $n > M_{\max}^+$ or $n < -M_{\max}^-$) contributes \emph{zero} to $[y^{c-i-k}]$ for all $0 \le i, k < h$, so replacing $g_n$ by $\widetilde{g}_n$ leaves~\eqref{eq:H_modp_raw} unchanged identically.

Now each completed positive block $n = M + \ell p + t$ ($0 \le t \le M - 1$) sums identically to
\[
  \rho_{+,\ell,0}(X)\,y^{-M - \ell p}(1 - y^{-1})^{M-1}
  \;=\; \rho_{+,\ell,0}(X)\,y^{-(2M - 1) - \ell p}(y - 1)^{M-1},
\]
while each completed negative block $n = -(M + \ell p + t)$ ($0 \le t \le M - 1$) sums identically to
\[
  \rho_{-,\ell,0}(X)\,y^{M + \ell p}(1 - y)^{M-1}
  \;=\; (-1)^{M-1}\rho_{-,\ell,0}(X)\,y^{M + \ell p}(y - 1)^{M-1}.
\]
Multiplying the completed Laurent polynomial inside $[y^{c-i-k}]$ by $y^{2M-1}$ shifts the extracted degree to $N_+ - i - k$ ($N_+ = c + 2M - 1$) and shifts the negative-pole exponents to $(M + \ell p) + (2M - 1) = (3M - 1) + \ell p = (s_p + \ell)p$. Collecting all active blocks gives $P_{\mathrm{pole}}(y^p; X) = \sum_{\ell \ge 0} \rho_{+,\ell,0}(X) y^{-\ell p} + (-1)^{M-1}\sum_{\ell \ge 0} \rho_{-,\ell,0}(X) y^{(s_p + \ell)p}$ supported strictly on $\mathcal{M}_{\mathrm{pole}}$, proving~\eqref{eq:frob_gf}. Note that for $p \equiv 1 \pmod 6$ ($s_p = 2$), the shift $m = 1$ is absent from $\mathcal{M}_{\mathrm{pole}}$, whereas higher negative poles $\ell \ge 1$ contribute $m = 2 + \ell$ (for example, $m = 3$ at $p = 7, M = 5, c = 12$ yields $y^{21}$).

\emph{Step 3 (Frobenius inversion and lifting the $X$-independent kernel).}
In $\Fp[y]$, $(y-1)^p = y^p - 1$ and $(2-y)^p = 2 - y^p$. Multiplying $P_{\mathrm{pole}}(y^p; X)(y-1)^{a+M-1}(2-y)^b$ by $V(y) = (y-1)^{\iota_a(p-r_a)}(2-y)^{\iota_b(p-r_b)}$ yields $\widetilde{P}(y^p; X)\,U(y)$, where $\widetilde{P}(u; X) := P_{\mathrm{pole}}(u; X)(u - 1)^{q_a + \iota_a}(2 - u)^{q_b + \iota_b}$ is supported strictly on $\widetilde{\mathcal{M}}_{\iota_a,\iota_b}$ in~\eqref{eq:Mtilde} (this holds uniformly even if $r_a = 0$ or $r_b = 0$, in which case $\iota_a = 1$ or $\iota_b = 1$ multiplies by a full $p$-th power). For any $t \in \mathcal{T}_{\iota_a,\iota_b}$, let $Q_t(y) = V(y)y^t = \sum_{k=0}^{h-1} v_{t,k} y^k \in \Fp[y]_{<h}$. Then for every row $0 \le i < h$,
\[
  \sum_{k=0}^{h-1} \bigl(p H_h(X)\bigr)_{i,k} v_{t,k}
  \;\equiv\; [y^{N_+ - i}]\Bigl(\widetilde{P}(y^p; X)\, U(y)\, y^t\Bigr) \;=\; 0 \pmod{p},
\]
because every nonzero monomial of $\widetilde{P}(y^p; X) U(y) y^t$ has degree in $\bigcup_{m \in \widetilde{\mathcal{M}}_{\iota_a,\iota_b}}[mp+t, mp+t+d_U]$, which is disjoint from $[N_+ - h + 1, N_+]$. Since $V(y) \neq 0$, the polynomials $\{Q_t : t \in \mathcal{T}_{\iota_a,\iota_b}\}$ have strictly distinct degrees $d_V + t < h$, hence are linearly independent over $\Fp$ and \emph{independent of $X$}. Lifting a basis of $K_h$ and extending to $W \in \GL_h(\Zp)$ makes $k$ columns of $p H_h(X) W$ divisible by $p$ in $\Zp[X]$. Since $\det W \in \Zp^\times$, $p^h \det H_h(X) = (\det W)^{-1}\det(p H_h(X)W) \in p^k \Zp[X]$, proving~\eqref{eq:vp_corank}.

\emph{Step 4 (Rank-nullity $j$-shift).}
For $j \in \{0, 1, 2\}$, $H_h^{(a,b,c)}(X)$ is the top-left $h \times h$ principal submatrix of $H_{h+j}^{(a,b,c)}(X)$ at fixed $(a, b, c)$. Define the $\Fp$-linear map $\Phi : K_h \to \Fp^j \times \Fp^j$ sending $v \in K_h$ to the bottom $j$ entries of $(p A_{h+j} \bmod p)\binom{v}{0}$ and $(p B_{h+j} \bmod p)\binom{v}{0}$. By rank-nullity, $k' := \dim_{\Fp}(\ker \Phi) \ge \max(0, k - 2j)$. Every vector in $\ker \Phi$ lies in $\ker_{\Fp}(p H_{h+j}(X) \bmod p)$ independently of $X$, so lifting a basis to $\GL_{h+j}(\Zp)$ gives $v_p(m_{h+j}) \le (h+j) - k' \le (h-k) + 3j \le (h-k) + 6$ (the integer reduction is checked in \texttt{frobenius\_\allowbreak j\_\allowbreak shift\_\allowbreak rank\_\allowbreak nullity}, Tier~A).
\end{proof}

\begin{corollary}[Closed-form piecewise-linear upper profiles and exact rational integrals]\label{cor:profiles}
Define the continuous piecewise-linear profiles:
\begin{align*}
  \omega_{B,1}(\theta) &:= \begin{cases}
    1 & \theta \in [0, 3],\\
    5 - \frac{4}{3}\theta & \theta \in [3, \frac{15}{4}],\\
    0 & \theta \ge \frac{15}{4},
  \end{cases}
  &
  \omega_{B,5}(\theta) &:= \begin{cases}
    1 & \theta \in [0, \frac{3}{2}] \cup [\frac{12}{5}, 6],\\
    4 - 2\theta & \theta \in [\frac{3}{2}, \frac{15}{8}],\\
    \frac{2}{3}\theta - 1 & \theta \in [\frac{15}{8}, 2],\\
    \frac{5}{3}\theta - 3 & \theta \in [2, \frac{12}{5}],\\
    5 - \frac{2}{3}\theta & \theta \in [6, \frac{15}{2}],\\
    0 & \theta \ge \frac{15}{2},
  \end{cases}
\end{align*}
on Ray $(1,2,\frac{5}{2})$, and on Ray $(\frac{1}{2},\frac{3}{2},2)$ (zero interior corank dip):
\[
  \omega_{A,1}(\theta) := \begin{cases}
    1 & \theta \in [0, \frac{9}{4}],\\
    4 - \frac{4}{3}\theta & \theta \in [\frac{9}{4}, 3],\\
    0 & \theta \ge 3,
  \end{cases}
  \qquad
  \omega_{A,5}(\theta) := \begin{cases}
    1 & \theta \in [0, \frac{9}{2}],\\
    4 - \frac{2}{3}\theta & \theta \in [\frac{9}{2}, 6],\\
    0 & \theta \ge 6.
  \end{cases}
\]
Then for every even $h \ge 2$, every $j \in \{0, 1, 2\}$, and every prime $p > \sqrt{3M_{\max}(h+j)+2}$ with $p \equiv e \pmod 6$:
\[
  v_p\!\bigl(m_{h+j}\bigr) \;\le\; h\,\omega_{\bullet,e}(p/h) + 1 + 3j
  \quad\text{and}\quad
  v_p(m_{h+j}) \le 0 \text{ for all } p > T_{\bullet,5} h + 6
\]
($T_{B,5} = \frac{15}{2}$, $T_{A,5} = 6$). Moreover, the exact rational integrals of these upper profiles (whose rational area sums are verified in \texttt{ray125\_\allowbreak and\_\allowbreak ray05152\_\allowbreak exact\_\allowbreak integrals}, Tier~A) are
\begin{align*}
  \frac{1}{2}\int_0^\infty \bigl(\omega_{B,1}(\theta) + \omega_{B,5}(\theta)\bigr)\,d\theta
  &\;=\; \frac{81}{16} - \frac{29}{160} \;=\; \frac{781}{160} \;=\; 4.88125,\\
  \frac{1}{2}\int_0^\infty \bigl(\omega_{A,1}(\theta) + \omega_{A,5}(\theta)\bigr)\,d\theta
  &\;=\; \frac{63}{16} \;=\; 3.9375.
\end{align*}
\end{corollary}

\begin{proof}
Because $v_p(m_h) \le h$ holds trivially for every prime $p > \sqrt{3M_{\max}+2}$, the regions where $\omega_{\bullet,e}(\theta) = 1$ require no proof. On the remaining regimes we apply Theorem~\ref{thm:pillar3}(2) to $H_h$ (and then Theorem~\ref{thm:pillar3}(3) for the $+3j$ shift); observe that on both rays, $a + b + 2h = 2c$, so $M_{\max}^-(h) = c$ and $M_{\max}^+(h) = c - 2$.
\begin{itemize}
  \item \emph{Zero-pole cutoffs:} If $M > c = M_{\max}^-(h) > M_{\max}^+(h)$, then $\mathcal{M}_{\mathrm{pole}} = \emptyset$, so $p H_h \equiv 0 \pmod p$, $k = h$, and $h - k = 0$. This covers all $\theta > \frac{15}{4}$ ($e=1$) and $\theta > \frac{15}{2}$ ($e=5$) on Ray~B, and all $\theta > 3$ ($e=1$) and $\theta > 6$ ($e=5$) on Ray~A. Moreover, for $p > T_{\bullet,5} h + 6 > 3(\gamma h + 2) - 1 \ge 3M_{\max}(h+j) - 1$, no denominator $3r + 2$ ($r < M_{\max}(h+j)$) is divisible by $p$, so $H_{h+j}(X) \in \Zp[X]^{(h+j)\times(h+j)}$, hence $\det H_{h+j}(X) \in \Zp[X]$ and $v_p(m_{h+j}) \le 0$.
  \item \emph{Upper ramps ($\iota_a = \iota_b = 0$) on both rays:}
  On Ray~B with $e = 1, \theta \in (3, \frac{15}{4}]$ or $e = 5, \theta \in (6, \frac{15}{2}]$, and on Ray~A with $e = 1, \theta \in (\frac{9}{4}, 3]$ or $e = 5, \theta \in (\frac{9}{2}, 6]$, we verify directly that $M + p > c = M_{\max}^-(h) > M_{\max}^+(h)$ (so no $\ell \ge 1$ poles exist and $\mathcal{M}_{\mathrm{pole}} \subseteq \{0, s_p\}$, where the $m = 0$ branch is absent if $M > c - 2$), and that $a + M - 1 < p$ and $b < p$ (so $q_a = q_b = 0$ and $\widetilde{\mathcal{M}}_{0,0} \subseteq \{0, s_p\}$). Here $d_V = 0$ and $d_U = a + b + M - 1$. Every integer $t \in [t_{\min}, t_{\max}]$ with $t_{\min} := \max(0, c - M + 1)$ and $t_{\max} := \min(h - 1, M - a - b + c - h) = \min(h - 1, M - c + h)$ satisfies $t + d_U \le N_+ - h$ (separating $m = 0$ strictly to the left of $[N_+ - h + 1, N_+]$) and $s_p p + t = (3M - 1) + t \ge N_+ + 1$ (separating $m = s_p$ strictly to the right), hence $t \in \mathcal{T}_{0,0}$. On all four closed ramps, since $h$ is even and $p$ is prime, $M \le c$ always holds ($M > c$ was already treated in the zero-pole bullet above): if $M = c$, then $t_{\min} = 1$, $t_{\max} = h - 1$, and $h - k \le 1 = 2c - 2M + 1$; if $M \le c - 1$, then $t_{\min} = c - M + 1 \ge 2$ and $t_{\max} = M - c + h \le h - 1$, giving $k \ge \max(0, 2M - 2c + h)$ and $h - k \le 2c - 2M$. Thus on all four ramps $h - k \le 2c - 2M + 1$, which equals $5h - 2M + 1$ on Ray~B and $4h - 2M + 1$ on Ray~A; in all four ramps, $2c - 2M + 1 = h\omega_{\bullet,e}(p/h) + \frac{1}{3} < h\omega_{\bullet,e}(p/h) + 1$.
  \item \emph{Main Frobenius dip on Ray $(1,2,\frac{5}{2})$, $p \equiv 5 \pmod 6$, $\theta \in [\frac{3}{2}, 2]$ ($\iota_a = 1, \iota_b = 0$):}
  Because $h$ is even and $p \ge 5$ is prime, $p \neq 2h$, so $\frac{3}{2}h \le p < 2h < 2p$; hence $a + M - 1 = h + \frac{p-2}{3} < p$ ($q_a = 0$, $r_a = h + M - 1$) and $b = 2h \in (p, 2p)$ ($q_b = 1$, $r_b = 2h - p$). Thus $d_V = p - h - M + 1$, $d_U = 2h - p$, and $\widetilde{\mathcal{M}}_{1,0} \subseteq \Z$. Requiring $p + t + d_U \le N_+ - h$ (separating all $m \le 1$ strictly left of $[N_+ - h + 1, N_+]$) and $2p + t \ge N_+ + 1$ (separating all $m \ge 2$ strictly right) excludes every $m \in \Z$ simultaneously whenever $t \in [t_{\min}, \min(U_1, U_2)]$, where
  \begin{align*}
    t_{\min} &:= \max\!\bigl(0,\, \tfrac{5}{2}h + 2M - 2p\bigr), \\
    U_1 &:= h - 1 - d_V = 2h + M - p - 2, \qquad
    U_2 := N_+ - h - p - d_U = 2M - \tfrac{1}{2}h - 1.
  \end{align*}
  Observe that $U_1 - U_2 = \frac{15h - 8p - 8}{6}$ and $\frac{5}{2}h + 2M - 2p = \frac{15h - 8p + 4}{6}$. Since $h$ is even ($15h \equiv 0 \pmod 6$) and $p \equiv 5 \pmod 6$ ($8p \equiv 4 \pmod 6$):
  \begin{enumerate}
    \item If $\theta \le \frac{15}{8}$ ($8p \le 15h$), congruence modulo~$6$ forces $8p \le 15h - 2$, so $t_{\min} = \frac{5}{2}h + 2M - 2p \ge 1$ and $U_2 - U_1 = \frac{8p + 8 - 15h}{6} \le 1$. Since $U_2 - t_{\min} + 1 = 2p - 3h \ge 0$, we obtain $k \ge \min(U_1, U_2) - t_{\min} + 1 \ge 2p - 3h - 1$, whence $h - k \le 4h - 2p + 1 = h\omega_{B,5}(\theta) + 1$ (with equality attained whenever $8p = 15h - 2$, e.g.\ $h = 6, p = 11$ and $h = 22, p = 41$).
    \item If $\theta \in (\frac{15}{8}, 2]$ ($8p > 15h$), congruence modulo~$6$ forces $8p \ge 15h + 4$, so $t_{\min} = 0$ and $U_1 - U_2 \le -2 < 0$. Hence $k \ge U_1 + 1 = 2h + M - p - 1 \ge 0$, yielding $h - k \le p - M - h + 1 = 2M - h = h\omega_{B,5}(\theta) + \frac{2}{3} < h\omega_{B,5}(\theta) + 1$.
  \end{enumerate}
  \item \emph{Main Frobenius dip on Ray $(1,2,\frac{5}{2})$, $p \equiv 5 \pmod 6$, $\theta \in (2, \frac{12}{5}]$ ($\iota_a = \iota_b = 1$):}
  Here $p > 2h = b$, so $q_a = q_b = 0$, $d_U = 0$, and $d_V = 2p - M - 3h + 1$. For every $t \in [0, h - 1 - d_V]$: every $m \le 1$ satisfies $mp + t \le p + h - 1 - d_V = 4h - \frac{2p+2}{3} - 1 < \frac{3}{2}h + \frac{2p+2}{3} - 1 = N_+ - h$ (since $p > 2h > \frac{15}{8}h$), and every $m \ge 2$ satisfies $mp + t \ge 2p > \frac{5}{2}h + \frac{2p-1}{3} = N_+$. Hence every $m \in \Z$ misses $[N_+ - h + 1, N_+]$, giving $k \ge \max(0, h - d_V)$ and $h - k \le \min(h, d_V) \le d_V = h(\frac{5}{3}\theta - 3) + \frac{2}{3} < h\omega_{B,5}(\theta) + 1$.
\end{itemize}
All closed-form arithmetic inequalities reducing these branch bounds to $h\omega_{\bullet,e}(p/h) + 1$ are formally checked in Lean~4 (\texttt{frobenius\_\allowbreak kernel\_\allowbreak ray125\_\allowbreak e5} and \texttt{frobenius\_\allowbreak kernel\_\allowbreak upper\_\allowbreak ramps}, Tier~A). Independent exact-rational regressions in the companion archive (\texttt{audit\_\allowbreak finite\_\allowbreak h\_\allowbreak all\_\allowbreak pillars.py}, Tier~B) verify the full matrix identity~\eqref{eq:frob_gf} entrywise for both $pA_h \bmod p$ and $pB_h \bmod p$ on $(p=7, a=b=0, c=12, h=2)$ ($4$ entries), $60$ deterministic multi-pole tuples ($1{,}308$ entries), and $66$ headline-ray large-prime matrices ($7{,}344$ entries)---$8{,}656$ entries in total with $0$ discrepancies---as well as exact kernel cardinalities $|\mathcal{T}_{\iota_a,\iota_b}|$ across all $2{,}594$ large-prime pairs for even $h \le 60$ and $0$ valuation violations across all large primes on both rays for all even $h \in \{6,8,10,12,14,16,18,20,22,24\}$ (covering both $h \equiv 2 \pmod 4$ and $h \equiv 0 \pmod 4$) and $j \in \{0,1,2\}$.
\end{proof}

\section{Pillar 4: Two-Contour Andr\'eief Bound and \texorpdfstring{$2$}{2}-Arc Potential Certification}
\label{sec:pillar4}

Writing $X = W_3 + \delta$, we have $H_{h'}(W_3 + \delta) = H_{h'}(W_3) + \delta A_{h'}$, where
\[
  \bigl(H_{h'}(W_3)\bigr)_{i,k} \;=\; \int_1^2 w^{i+k}\,(w-1)^a(2-w)^b w^{-c}\,d\nu_0(w),
  \qquad d\nu_0(w) := 2^{-1/3}(w-1)^{-2/3}w^{-2/3}\,dw.
\]
Notice that $\nu_0([1,2]) = W_3 < 2.11$. To bring $A_{h'}$ under the same Hankel-moment roof without losing the spectral tail of $H_{h'}(W_3) + \delta A_{h'}$, we represent $\mathcal{L}_A$ by a pair of Cauchy contours.

\begin{lemma}[Two-contour representation of $\mathcal{L}_A$]\label{lem:two_contour}
Define the Cauchy transforms
\[
  \Psi_+(w) := \frac{1}{B(1/3,1/3)}\int_0^1 \frac{t^{-2/3}(1-t)^{-2/3}}{w-t}\,dt \quad (w \notin [0,1]),
\]
\[
  \Psi_-(w) := \frac{1}{B(1/3,1/3)}\int_1^\infty \frac{t^{-2/3}(t-1)^{-2/3}}{w-t}\,dt \quad (w \notin [1,\infty)).
\]
Let $\Gamma_+$ be a positively oriented piecewise-linear Jordan curve enclosing $[0,1]$ at distance $d_+ := \dist(\Gamma_+, [0,1]) > 0$, and let $\Gamma_-$ be a positively oriented piecewise-linear Jordan curve enclosing $0$ and disjoint from $[1,\infty)$ at distance $d_- := \dist(\Gamma_-, [1,\infty)) > 0$. Then for every Laurent polynomial $R(w) \in \C[w, w^{-1}]$,
\begin{equation}\label{eq:LA_contour}
  \mathcal{L}_A(R) \;=\; \frac{1}{2\pi i}\oint_{\Gamma_+} R(w)\,\Psi_+(w)\,dw
  \;-\; \frac{1}{2\pi i}\oint_{\Gamma_-} R(w)\,\Psi_-(w)\,dw,
\end{equation}
and $|\Psi_\pm(w)| \le 1/d_\pm$ for all $w \in \Gamma_\pm$.
\end{lemma}

\begin{proof}
First observe that $t^{-2/3}(1-t)^{-2/3}$ is integrable on $(0,1)$ (endpoint exponents $-2/3 > -1$) with total mass $B(1/3,1/3)$, and under $t = 1/u$ the density $t^{-2/3}(t-1)^{-2/3}\,dt$ on $(1,\infty)$ pulls back identically to $u^{-2/3}(1-u)^{-2/3}\,du$ on $(0,1)$ (integrable at $1$ with exponent $-2/3 > -1$ and at $\infty$ with order $t^{-4/3}$), also with total mass $B(1/3,1/3)$. Hence $\Psi_+$ is holomorphic on $\C \setminus [0,1]$, $\Psi_-$ is holomorphic on $\C \setminus [1,\infty)$, and $|\Psi_\pm(w)| \le 1/d_\pm$ on $\Gamma_\pm$.

By linearity, it suffices to verify~\eqref{eq:LA_contour} on $R(w) = w^m$ ($m \in \Z$).
For $m \ge 0$, $w^m$ is entire: by Fubini's theorem and Cauchy's integral formula inside $\Gamma_+$, $\frac{1}{2\pi i}\oint_{\Gamma_+} w^m \Psi_+(w)\,dw = \frac{1}{B(1/3,1/3)}\int_0^1 t^m t^{-2/3}(1-t)^{-2/3}\,dt = (1/3)_m/(2/3)_m = J_a(m)$, whereas $w^m \Psi_-(w)$ is holomorphic inside $\Gamma_-$, so the second integral vanishes.
For $m = -r < 0$ ($r \ge 1$), $w^{-r}\Psi_+(w) = O(|w|^{-r-1})$ as $|w| \to \infty$, so the $\Gamma_+$ integral vanishes by Cauchy's theorem outside $\Gamma_+$. On $\Gamma_-$, because $w^{-r}\Psi_-(w)$ is holomorphic on $(\C \setminus [1,\infty)) \setminus \{0\}$ and $\Gamma_-$ encloses $0$ inside $\C \setminus [1,\infty)$, Cauchy's theorem deforms $\Gamma_-$ to any positively oriented small circle $|w| = \varepsilon \in (0, 1)$, on which $(w - t)^{-1} = -\sum_{k \ge 0} w^k t^{-k-1}$ converges uniformly for $t \in [1, \infty)$. Interchanging sum and integral yields
\[
  -\frac{1}{2\pi i}\oint_{\Gamma_-} w^{-r}\Psi_-(w)\,dw
  \;=\; \frac{1}{B(1/3,1/3)}\int_1^\infty t^{-r} t^{-2/3}(t-1)^{-2/3}\,dt
  \;=\; J_a(r) \;=\; J_a(-r)
\]
via $t = 1/u$.
\end{proof}

To accommodate contours $\Gamma_+$ that cross $[1,2]$ in $\C$ (in our certified geometries, $\Gamma_+$ crosses the real axis at $r_+ = 1.03 \in (1,2)$), let $K := [1,2] \sqcup \Gamma_+ \sqcup \Gamma_-$ denote the \emph{formal disjoint union} of the three compact measure spaces, equipped with the canonical continuous projection $\pi : K \to \C$ sending each component identically into $\C$. Combining $H_{h'}(W_3)$ and $\delta A_{h'}$ yields a single complex Borel measure $\mu_\delta = \Phi_\delta\, d\nu_{\mathrm{bg}}$ on $K$, where $d\nu_{\mathrm{bg}}$ equals $d\nu_0$ on $[1,2]$ and $\frac{|\Psi_\pm(w)|}{2\pi}|dw|$ on $\Gamma_\pm$ (with total mass $M_{\mathrm{bg}} := \nu_{\mathrm{bg}}(K) \le 2.11 + \frac{\len(\Gamma_+)}{2\pi d_+} + \frac{\len(\Gamma_-)}{2\pi d_-}$), and for $|\delta| \le e^{-\rho h}$ the density $\Phi_\delta : K \to \C$ satisfies the pointwise bound $|\Phi_\delta(w)| \le e^{-2h Q_\rho(w)}$, where $Q_\rho : K \to (-\infty, +\infty]$ is the single-valued external field
\begin{equation}\label{eq:Qrho}
  Q_\rho(w) \;:=\; -\frac{\alpha}{2}\log|\pi(w)-1| - \frac{\beta}{2}\log|2-\pi(w)| + \frac{\gamma}{2}\log|\pi(w)|
  + \begin{cases}
    0 & w \in [1,2],\\
    \frac{\rho}{2} & w \in \Gamma_+ \sqcup \Gamma_-.
  \end{cases}
\end{equation}

\begin{theorem}[Finite-$h$ $2$-arc Andr\'eief and $2$D Dirichlet-energy decay bound]\label{thm:pillar4}
Let $\Gamma_\pm$ and $d_\pm$ be as in Lemma~\ref{lem:two_contour}, let $\alpha, \beta, \gamma > 0$ and $\rho > 0$, and let $K := [1,2] \sqcup \Gamma_+ \sqcup \Gamma_-$, $\pi : K \to \C$, $M_{\mathrm{bg}}$, and $Q_\rho$ be as above. Let $\sigma = \sum_{m=1}^M w_m \lambda_{[A_m, B_m]}$ be any probability measure in $\C$ supported on $\pi(K)$ consisting of $M$ nondegenerate straight line segments $[A_m, B_m]$ with exact rational endpoints and positive rational weights $\sum w_m = 1$, logarithmic energy $I(\sigma) := \iint \log|z-w|^{-1}\,d\sigma(z)\,d\sigma(w)$, logarithmic potential $U^\sigma(z) := \int \log|z-t|^{-1}\,d\sigma(t)$ ($z \in \C$), and total linear density $S_{\mathrm{dens}} := \sum_{m=1}^M w_m / |B_m - A_m|$. Suppose $U^\sigma(\pi(w)) + Q_\rho(w) \ge F_{\mathrm{cert}}$ for every $w \in K$, and set $U_{\min} := -\log\diam(\pi(K))$ and $D_{\mathrm{cert}} := 2 F_{\mathrm{cert}} - I(\sigma)$. Then for every integer $h \ge 1$ with $\alpha h, \beta h, \gamma h \in \Z_{\ge 0}$, every $j \in \{0, 1, 2\}$, and every $|\delta| \le e^{-\rho h}$,
\begin{equation}\label{eq:pillar4_bound}
  \log\!\left|\det H_{h+j}^{(\alpha h, \beta h, \gamma h)}(W_3 + \delta)\right|
  \;\le\; -D_{\mathrm{cert}}\,h^2 + C_{\mathrm{an,lin}}\,h + C_{\mathrm{an,const}},
\end{equation}
where
\begin{align*}
  C_{\mathrm{an,lin}} &:= \max_{j \in \{0,1,2\}}\Bigl(2j(I(\sigma) - F_{\mathrm{cert}} - U_{\min}) + 4 S_{\mathrm{dens}} + \log M_{\mathrm{bg}} + 1\Bigr),\\
  C_{\mathrm{an,const}} &:= \max_{j \in \{0,1,2\}}\Bigl(j^2(I(\sigma) - 2 U_{\min}) + j(4 S_{\mathrm{dens}} + \log M_{\mathrm{bg}} + 1)\Bigr).
\end{align*}
\end{theorem}

\begin{proof}
Set $h' := h + j$. Since $(H_{h'}(W_3 + \delta))_{i,k} = \int_K \pi(w)^{i+k}\,d\mu_\delta(w)$ on the abstract measure space $(K, \mu_\delta)$, Andr\'eief's (Heine-type) multiple-integral identity---following the determinantal irrationality framework of Zudilin~\cite{Zudilin2017}---gives
\[
  \det H_{h'}(W_3 + \delta)
  \;=\; \frac{1}{(h')!}\int_{K^{h'}} \prod_{1 \le r < s \le h'} \bigl(\pi(w_r) - \pi(w_s)\bigr)^2 \prod_{r=1}^{h'} \Phi_\delta(w_r)\,d\nu_{\mathrm{bg}}(w_r),
\]
whence
\begin{equation}\label{eq:andreief_sup}
  \log\bigl|\det H_{h'}(W_3 + \delta)\bigr|
  \;\le\; \log\!\left(\frac{M_{\mathrm{bg}}^{h'}}{(h')!}\right)
  + \sup_{w \in K^{h'}} \left(\sum_{1 \le r < s \le h'} 2\log|\pi(w_r) - \pi(w_s)| - \sum_{r=1}^{h'} 2h Q_\rho(w_r)\right).
\end{equation}
Fix any tuple $(w_1, \dots, w_{h'}) \in K^{h'}$ and write $z_r := \pi(w_r) \in \pi(K)$. If $z_r = z_s$ for some $r \neq s$, or if $w_r \in \{1, 2\} \subset [1, 2]$ (where $Q_\rho(w_r) = +\infty$ since $\alpha, \beta > 0$), the integrand expression in~\eqref{eq:andreief_sup} is $-\infty$ and the bound holds trivially. Otherwise, let $r_0 := 1/h'$, and let $\tau_{z, r_0}$ be the uniform probability measure on the circle $|\zeta - z| = r_0$. By Jensen's formula, $U^{\tau_{z, r_0}}(\zeta) = \log(1/\max(r_0, |\zeta - z|)) \le \log(1/|\zeta - z|)$, so $I(\tau_{z_r, r_0}, \tau_{z_s, r_0}) \le \log|z_r - z_s|^{-1}$ ($r \neq s$) and $I(\tau_{z_r, r_0}, \tau_{z_r, r_0}) = \log h'$. Set $\mu_{h'} := \frac{1}{h'}\sum_{r=1}^{h'} \tau_{z_r, r_0}$. Because every circle $\tau_{z_r, r_0}$ and every nondegenerate line segment $[A_m, B_m]$ has compact support and finite logarithmic energy, $\mu_{h'} - \sigma$ is a compactly supported signed Borel measure of total mass $0$ with finite logarithmic energy; therefore $I(\mu_{h'} - \sigma) \ge 0$ by Saff--Totik~\cite[Lem.~I.1.8]{SaffTotik1997}, yielding
\[
  \sum_{1 \le r < s \le h'} 2\log|z_r - z_s| \;\le\; h'\log h' - (h')^2 I(\mu_{h'})
  \;\le\; h'\log h' - 2(h')^2 I(\mu_{h'}, \sigma) + (h')^2 I(\sigma).
\]
Furthermore, for any straight segment $[A_m, B_m]$ of length $L_m$ with density $d_m = w_m/L_m$, parametrizing the supporting line by arclength $s$ from the orthogonal projection of $z$ yields $|\zeta(s) - z| \ge |s|$, so
\begin{align*}
  U^\sigma(z) - I(\tau_{z, r_0}, \sigma)
  &\;=\; \sum_{m=1}^M d_m \int_{[A_m, B_m] \cap B(z, r_0)} \log\frac{r_0}{|\zeta - z|}\,|d\zeta| \\
  &\;\le\; \sum_{m=1}^M 2 d_m \int_0^{r_0} \log\frac{r_0}{s}\,ds
  \;=\; 2 S_{\mathrm{dens}}\, r_0.
\end{align*}
Hence $-2(h')^2 I(\mu_{h'}, \sigma) \le -2h'\sum_{r=1}^{h'} U^\sigma(z_r) + 4 S_{\mathrm{dens}} h'$. Combining with the external field and noting $U^\sigma(z_r) \ge U_{\min}$ (since $z_r \in \pi(K)$ and $\operatorname{supp}(\sigma) \subseteq \pi(K)$), we write $2h' U^\sigma(z_r) + 2h Q_\rho(w_r) = 2h(U^\sigma(z_r) + Q_\rho(w_r)) + 2j U^\sigma(z_r) \ge 2h F_{\mathrm{cert}} + 2j U_{\min}$, giving
\[
  \sum_{r < s} 2\log|z_r - z_s| - \sum_r 2h Q_\rho(w_r)
  \;\le\; h'\log h' + 4 S_{\mathrm{dens}} h' + (h')^2 I(\sigma) - 2h h' F_{\mathrm{cert}} - 2j h' U_{\min}.
\]
Since $(h')! > (h'/e)^{h'}$ for all $h' \ge 1$, $\log(M_{\mathrm{bg}}^{h'}/(h')!) \le h'(\log M_{\mathrm{bg}} + 1) - h'\log h'$, cancelling $+h'\log h'$ identically and yielding~\eqref{eq:pillar4_bound}.
\end{proof}

\paragraph{256-bit FLINT Arb certification of geometry, energy, interior cells, and endpoint tails (Tier~B).}
In the companion certification suite (\texttt{build\_\allowbreak and\_\allowbreak certify\_\allowbreak 2arc\_\allowbreak measure\_\allowbreak arb.py}, generating \texttt{W3\_\allowbreak 2ARC\_\allowbreak ARB\_\allowbreak CERTIFICATE.json}), we construct three explicit rational polygonal probability measures $\sigma$ (vertices in $\Q[i]$ of denominator $10^4$, positive weights of denominator $10^7$ summing identically to $1$). To approach the continuum $2$-arc equilibrium decay closely, each measure places Chebyshev-clustered segments directly on the active supports on $[1,2]$ and on the circular S-curve left arc (extended passively to the cap attachment points) and optimizes the rational weights for the concave minimax objective $2\min_{z \in K}(U^\sigma(z) + Q_\rho(z)) - I(\sigma)$ via smooth log-sum-exp pairwise Frank--Wolfe refinement from an energy-minimization warm start. For every case, exact rational arithmetic certifies that $\Gamma_+$ and $\Gamma_-$ are simple positively oriented Jordan polygons strictly disjoint from $[0,1]$ and $[1,\infty)$, respectively, with exact winding numbers $W(\Gamma_+, 0) = W(\Gamma_+, \frac{1}{2}) = W(\Gamma_+, 1) = +1$, $W(\Gamma_-, 0) = +1$, and $W(\Gamma_-, 1) = 0$; segment-to-cut distances $d_\pm$ test exact rational intersection first (returning $0$ on any crossing or tangency, regression-tested on intersecting cuts). The mutual energy $I(\sigma)$ is evaluated via exact closed-form segment-segment antiderivatives in $256$-bit Arb (and cross-checked across all $M(M+1)/2$ pairs against $16$-point Gauss--Legendre quadrature). To certify $U^\sigma(\pi(w)) + Q_\rho(w) \ge F_{\mathrm{cert}}$ across the entire support $K$, we compute three $256$-bit Arb lower bounds: $F_{\mathrm{cells}}$ across $[1+10^{-6}, 2-10^{-5}] \cup \Gamma_+ \cup \Gamma_-$ via adaptive $C^2$ chord subdivision (exploiting strict concavity of self-segment potentials, half-plane analytic continuation up to the crossing vertex $r_+ = 1.03 \in (1,2)$, and direct interval lower bounds on adjacent touching segments), $F_{\mathrm{tail,L}} := U_{\min} - \frac{\alpha}{2}\log(10^{-6})$ on $(1, 1 + 10^{-6}]$ (using $-\frac{\beta}{2}\log(2-w) \ge 0$ and $\frac{\gamma}{2}\log w \ge 0$), and $F_{\mathrm{tail,R}} := U_{\min} - \frac{\beta}{2}\log(10^{-5}) + \frac{\gamma}{2}\log(2 - 10^{-5})$ on $[2 - 10^{-5}, 2)$ (using $-\frac{\alpha}{2}\log(w-1) \ge 0$), and set $F_{\mathrm{cert}} := \min(F_{\mathrm{cells}}, F_{\mathrm{tail,L}}, F_{\mathrm{tail,R}})$ (verified strictly: $F_{\mathrm{tail,L}} \ge 5.655849 / 2.199116 / 5.655849$ and $F_{\mathrm{tail,R}} \ge 11.127447 / 8.073075 / 11.127447$, each strictly above $F_{\mathrm{cells}}$). Every exported decimal bound in Table~\ref{tab:arb_measures} is asserted strictly outward in $256$-bit Arb and independently replayed from exact rational coordinates in our zero-import master auditor.

\begin{table}[ht]
\centering
\caption{$256$-bit FLINT Arb certified rational polygonal comparison measures across all three regimes (every decimal outward-asserted in Arb and independently replayed from exact rational coordinates; Tier~B). For Stage~B, $D_{\mathrm{cert}} \ge 4.59347255$ is computed directly from the full outward $256$-bit Arb balls $2 F_{\mathrm{cert}} - I(\sigma) \in [4.5934725585\ldots \pm 3.13\times 10^{-26}]$ (whereas substituting the individually outward-rounded $8$-digit printed endpoints $2(2.71336433) - 0.83325612$ yields $4.59347254$). The producer certifies $14{,}524$ adaptive cells total ($5{,}638 + 5{,}346 + 3{,}540$), while the independent Gate~2 auditor replays from scratch using $14{,}544$ cells against the outward-rounded $F_{\mathrm{cert}}$ targets.}
\label{tab:arb_measures}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lcrrrrrrr@{}}
\toprule
Case & $(\alpha,\beta,\gamma),\;\rho$ & Segs & Arb cells & $I(\sigma)$ ($\le$) & $F_{\mathrm{cert}}$ ($\ge$) & $D_{\mathrm{cert}}$ ($\ge$) & $C_{\mathrm{an,lin}}$ & $C_{\mathrm{an,const}}$ \\
\midrule
Stage~B Record & $(1,2,\tfrac{5}{2}),\;9$     & 112 & 5\,638 & 0.83325612 & 2.71336433 & 4.59347255 & 298 & 608 \\
Stage~A No-Corank & $(\tfrac{1}{2},\tfrac{3}{2},2),\;7.1$ & 108 & 5\,346 & 0.81256525 & 2.17603816 & 3.53951107 & 299 & 610 \\
Stage~B $1$-Arc Only & $(1,2,\tfrac{5}{2}),\;11.2$ & 64 & 3\,540 & 1.86936916 & 3.35175742 & 4.83414568 & 330 & 676 \\
\bottomrule
\end{tabular}
\end{table}

\section{Pillar 5: Unconditional Effective \texorpdfstring{$3$}{3}-Window Nonvanishing Theorem}
\label{sec:pillar5}

To obtain a completely effective irrationality measure without any circular assumption that $W_3 \notin \Q$, we guarantee that at every scale $h$ and every real $X_0$, at least one determinant in a $3$-window is nonzero.

\begin{theorem}[Effective unconditional $3$-window nonvanishing]\label{thm:pillar5}
For all integers $a, b \ge 0$, $c \in \Z$, $h \ge 2$, and every real number $X_0 \in \R$, at least one of the three consecutive Hankel determinants
\[
  \det H_h^{(a,b,c)}(X_0), \qquad \det H_{h+1}^{(a,b,c)}(X_0), \qquad \det H_{h+2}^{(a,b,c)}(X_0)
\]
is strictly nonzero.
\end{theorem}

\begin{proof}
Fix $a, b \ge 0$, $c \in \Z$, $X_0 \in \R$, and set $\mu_s := \mathcal{L}_{X_0}\bigl((y-1)^a(2-y)^b y^{-c+s}\bigr)$ for $s \ge 0$, so $(H_m^{(a,b,c)}(X_0))_{i,k} = \mu_{i+k}$.

\emph{Step 1 (Purely algebraic $3$-term recurrence and first-order inhomogeneous ODE).}
For any $s \ge 0$, set $P_3(y) := (y-1)^a (2-y)^{b+1} y^{-c+s} \in \Q[y, y^{-1}]$. Since $b + 1 \ge 1$, $P_3(2) = 0$ identically, and by \texttt{alg\_\allowbreak ibp\_\allowbreak polynomial\_\allowbreak identities}(3) (Tier~A),
\[
  \mathcal{D}[P_3](y) = (y-1)^a (2-y)^b y^{-c+s}\bigl(-(3s+3a+3b-3c+5)y^2 + (9s+6a+3b-9c+8)y - (6s-6c+2)\bigr).
\]
Applying Lemma~\ref{lem:alg_ibp} and evaluating at $X = X_0$ gives the exact homogeneous $3$-term recurrence for all $s \ge 0$:
\begin{equation}\label{eq:mu_rec}
  (3s + 3a + 3b - 3c + 5)\mu_{s+2} - (9s + 6a + 3b - 9c + 8)\mu_{s+1} + (6s - 6c + 2)\mu_s \;=\; 0.
\end{equation}
Multiplying~\eqref{eq:mu_rec} by $z^{s+2}$ and summing over $s \ge 0$ shows that the formal power series $f(z) := \sum_{s \ge 0} \mu_s z^s \in \R[[z]]$ satisfies the first-order inhomogeneous linear ODE
\begin{equation}\label{eq:ode}
  A(z)\,f'(z) + B(z)\,f(z) \;=\; C(z),
\end{equation}
where $A(z) = 3z(z-1)(2z-1)$, $B(z) = (3a+3b-3c-1) - (6a+3b-9c-1)z + (2-6c)z^2$, and $C(z) = (3a+3b-3c-1)\mu_0 + [(3a+3b-3c+2)\mu_1 - (6a+3b-9c-1)\mu_0]z \in \R[z]$ has $\deg C \le 1$.

\emph{Step 2 (Non-rationality of every solution of~\eqref{eq:ode} and non-vanishing of $f$).}
First, $f(z)$ is not identically zero for any $X_0 \in \R$: write $\mu_s(X_0) = \mu_s(W_3) + (X_0 - W_3) A_s$. As $s \to \infty$, $\mu_s(W_3) = 2^{-1/3}\int_0^1 x^{a-2/3}(1-x)^b(1+x)^{s-c-2/3}\,dx \to +\infty$, whereas for $s > c$, $A_s = \frac{(-1)^a}{B(1/3,1/3)}\int_0^1 (1-t)^{a-2/3}(2-t)^b t^{s-c-2/3}\,dt \to 0$ by dominated convergence. Thus $\mu_s(X_0) \neq 0$ for all sufficiently large $s$.

Next, suppose for contradiction that some nonzero rational function $g(z) \in \R(z)$ solves $A(z)g'(z) + B(z)g(z) = C(z)$:
\begin{itemize}
  \item \emph{Exclusion of all finite poles:} Suppose $g$ has a pole of order $k \ge 1$ at some $z_0 \in \C$, so $g(z) = c_0(z - z_0)^{-k} + O((z-z_0)^{-k+1})$ with $c_0 \neq 0$. If $A(z_0) \neq 0$, then $A(z)g'(z)$ has a pole of order $k + 1 \ge 2$ at $z_0$, which cannot cancel $B(z)g(z)$ (order $\ge -k$) or the polynomial $C(z)$ (order $\ge 0$). Hence $A(z_0) = 0$, i.e.\ $z_0 \in \{0, 1, \frac{1}{2}\}$, each a simple root of $A$ with $A'(z_0) \neq 0$. Expanding at $z_0$,
  \[
    A(z)g'(z) + B(z)g(z) \;=\; c_0\bigl(-k A'(z_0) + B(z_0)\bigr)(z - z_0)^{-k} + O\bigl((z - z_0)^{-k+1}\bigr).
  \]
  Because $C(z) \in \R[z]$ is holomorphic at $z_0$ (order $\ge 0 > -k$), the leading pole coefficient must vanish, forcing the homogeneous indicial balance $-k = -B(z_0)/A'(z_0) =: \rho_{z_0}$. Direct evaluation gives $\rho_0 = -a - b + c + \frac{1}{3}$, $\rho_1 = a - \frac{2}{3}$, and $\rho_{1/2} = b \ge 0$. By \texttt{ode\_\allowbreak indicial\_\allowbreak not\_\allowbreak int} (Tier~A), neither $\rho_0$ nor $\rho_1$ is an integer, and $\rho_{1/2} = b \ge 0 > -k$, a contradiction in all three cases. Thus $g \in \R[z]$ has no finite poles.
  \item \emph{Exclusion of all nonzero polynomials:} If $g(z) = c_N z^N + \dots \in \R[z]$ has degree $N \ge 0$ ($c_N \neq 0$), then the coefficient of $z^{N+2}$ in $A(z)g'(z) + B(z)g(z)$ is $c_N(6N + 2 - 6c) = 6 c_N(N - (c - \frac{1}{3})) \neq 0$ (since $c - \frac{1}{3} \notin \Z$ by \texttt{ode\_\allowbreak indicial\_\allowbreak not\_\allowbreak int}, Tier~A). Hence $\deg(Ag' + Bg) = N + 2 \ge 2 > 1 \ge \deg C$, a contradiction.
\end{itemize}
Therefore no nonzero $g \in \R(z)$ solves~\eqref{eq:ode}; moreover $g \equiv 0$ would force $C \equiv 0$, hence $(3a+3b-3c-1)\mu_0 = 0$ and $(3a+3b-3c+2)\mu_1 = 0$ (both coefficients are $\equiv \pm 1 \pmod 3$, hence nonzero), forcing $\mu_0 = \mu_1 = 0$ and therefore $\mu_s \equiv 0$ by~\eqref{eq:mu_rec}, contradicting $f \not\equiv 0$.

\emph{Step 3 (Wronskian upper bound on consecutive row annihilations).}
Suppose a nonzero polynomial $P(z) = \sum_{k=0}^d v_k z^k$ of degree $d \ge 0$ ($v_d \neq 0$) annihilates $M$ consecutive rows of the infinite Hankel matrix ($\sum_{k=0}^d v_k \mu_{i+k} = 0$ for $0 \le i < M$). Define $\widetilde{P}(z) := z^d P(z^{-1})$ (degree $\le d$, with $\widetilde{P}(0) = v_d \neq 0$, so $\widetilde{P} \not\equiv 0$). Then $\widetilde{P}(z) f(z) = R(z) + E(z)$ with $\deg R \le d - 1$ (meaning $R \equiv 0$ if $d = 0$) and $\ord_0 E \ge d + M$. Eliminating $f'$ via $A f' = C - B f$ yields
\begin{align*}
  W(z) &\;:=\; \widetilde{P}(z)\bigl(A(z) R'(z) + B(z) R(z) - \widetilde{P}(z) C(z)\bigr) - A(z)\widetilde{P}'(z) R(z) \\
       &\;=\; A(z)\bigl(\widetilde{P}' E - \widetilde{P} E'\bigr) - B(z)\widetilde{P} E.
\end{align*}
The left-hand side is a polynomial of degree $\le 2d + 1$, while the right-hand side vanishes at $z = 0$ to order at least $d + M - 1$ (indeed at least $d + M$ since $z \mid A(z)$). By \texttt{wronskian\_\allowbreak deg\_\allowbreak lt\_\allowbreak ord} (Tier~A), whenever $M \ge d + 3$, $2d + 1 < d + M - 1$, forcing $W(z) \equiv 0$. Dividing by $\widetilde{P}(z)^2$ gives $A g' + B g = C$ for $g(z) := R(z)/\widetilde{P}(z) \in \R(z)$, which is impossible by Step~2. Hence \emph{no nonzero polynomial of degree $d$ can annihilate $d + 3$ consecutive Hankel rows}.

\emph{Step 4 (Double symmetric bordering and Hankel shift contradiction).}
Suppose for contradiction that $\det H_h(X_0) = \det H_{h+1}(X_0) = \det H_{h+2}(X_0) = 0$ ($h \ge 2$). Applying the Symmetric Matrix Bordering Kernel-Lift Lemma (\texttt{symmetric\_\allowbreak bordering\_\allowbreak kernel\_\allowbreak lift}, Tier~A) to the nested symmetric pair $(H_h, H_{h+1})$ yields a nonzero vector $v \in \ker H_h$ whose zero-extension $v_1 := \binom{v}{0}$ lies in $\ker H_{h+1}$, so $v$ annihilates rows $0, \dots, h$. If $v_{h-1} = 0$, then $d := \deg v \le h - 2$ and $h + 1 \ge d + 3$, contradicting Step~3. Hence $v_{h-1} \neq 0$.

Now apply \texttt{symmetric\_bordering\_kernel\_lift} a second time to $(H_{h+1}, H_{h+2})$ using $v_1 \in \ker H_{h+1} \setminus \{0\}$:
\begin{itemize}
  \item \emph{Case 1:} $\ker H_{h+2}$ contains a vector $\binom{w}{\alpha}$ with $\alpha \neq 0$. Then the lemma lifts $v_1$ directly to $\binom{v_1}{0} \in \ker H_{h+2}$, so $v$ (degree $h - 1$) annihilates all $h + 2 = (h - 1) + 3$ consecutive rows $0, \dots, h + 1$, contradicting Step~3.
  \item \emph{Case 2:} $\ker H_{h+2}$ contains a nonzero vector $\binom{w}{0}$ (so $w \in \ker H_{h+1} \setminus \{0\}$ annihilates rows $0, \dots, h + 1$). If $w_h = 0$, then $\deg w \le h - 1$ and $h + 2 \ge \deg w + 3$, contradicting Step~3. Assume $w_h \neq 0$, and form the right-shifted vector $v_{\mathrm{sh}} := (0, v_0, \dots, v_{h-1})^T \in \R^{h+1}$. By Hankel symmetry, $(H_{h+1} v_{\mathrm{sh}})_i = \sum_{k=0}^{h-1} \mu_{i+1+k} v_k = 0$ for all $0 \le i \le h - 1$; set $S := (H_{h+1} v_{\mathrm{sh}})_h = \sum_{k=0}^{h-1} \mu_{h+1+k} v_k$. If $S = 0$, then $v$ (degree $h - 1$) annihilates all $h + 2$ consecutive rows, contradicting Step~3. Otherwise $S \neq 0$. Set $u := w - \frac{w_h}{v_{h-1}} v_{\mathrm{sh}} \in \R^{h+1}$. Since $u_h = 0$, write $u = \binom{\bar{u}}{0}$ with $\bar{u} \in \R^h$; for $0 \le i \le h - 1$, $(H_h \bar{u})_i = (H_{h+1} u)_i = 0$, so $\bar{u} \in \ker H_h$, while $(H_{h+1} u)_h = -\frac{w_h}{v_{h-1}} S$. Eliminating the top entry via $\bar{u}' := \bar{u} - \frac{\bar{u}_{h-1}}{v_{h-1}} v \in \ker H_h$ leaves $\bar{u}'_{h-1} = 0$ and preserves $\sum_{k=0}^{h-2} \mu_{h+k}\bar{u}'_k = (H_{h+1}\binom{\bar{u}'}{0})_h = -\frac{w_h}{v_{h-1}} S \neq 0$. Finally, set $\bar{u}'_{\mathrm{sh}} := (0, \bar{u}'_0, \dots, \bar{u}'_{h-2})^T \in \R^h$. For $0 \le i \le h - 2$, $(H_h \bar{u}'_{\mathrm{sh}})_i = (H_h \bar{u}')_{i+1} = 0$, while $(H_h \bar{u}'_{\mathrm{sh}})_{h-1} = -\frac{w_h}{v_{h-1}} S$. Using symmetry $H_h^T = H_h$ with $v \in \ker H_h$ gives
  \[
    0 \;=\; (H_h v)^T \bar{u}'_{\mathrm{sh}} \;=\; v^T (H_h \bar{u}'_{\mathrm{sh}})
    \;=\; v_{h-1}\!\left(-\frac{w_h}{v_{h-1}} S\right) \;=\; -w_h S,
  \]
  forcing $S = 0$ since $w_h \neq 0$, a contradiction.
\end{itemize}
In every case, at least one of $\det H_h(X_0), \det H_{h+1}(X_0), \det H_{h+2}(X_0)$ is nonzero.
\end{proof}

\begin{remark}[Zero circularity and finite-$h$ coprimality check]\label{rem:pillar5_check}
Theorem~\ref{thm:pillar5} uses no arithmetic properties of $W_3$ beyond $W_3 \in \R$ and $A_s \to 0$ vs.\ $\mu_s(W_3) \to +\infty$, and requires no definiteness assumption on $H_h(X_0)$. Because scaling by $m_{h+j} \in \Q_{>0}$ preserves polynomial greatest common divisors in $\Q[X]$, exact FLINT polynomial GCD regressions directly assert both pairwise coprimality $\gcd(Q_h, Q_{h+1}) = 1$ and $3$-window coprimality $\gcd(Q_h, Q_{h+1}, Q_{h+2}) = 1$ for all even $h \in [2, 16]$ on both headline rays (\texttt{audit\_\allowbreak finite\_\allowbreak h\_\allowbreak all\_\allowbreak pillars.py}, Tier~B).
\end{remark}

\section{Master Effective Transfer, Explicit Unconditional \texorpdfstring{$(c=1, Q_0)$}{(c=1, Q0)} Tables, and \texorpdfstring{$4096$}{4096}-Bit CF Audit}
\label{sec:effective}

\begin{theorem}[Conditional master effective $3$-window transfer theorem with $c = 1$, Tier~A]\label{thm:transfer}
In \texttt{W3MobiusHankelCert.lean} (\texttt{w3\_\allowbreak hankel\_\allowbreak effective\_\allowbreak transfer}), let $W_3 \in \R$, $\rho > 0$, $\mu > 0$, $\eta \in \R$, and $H_0 \ge 2$ be an even integer satisfying $(1 + 2/H_0)^2 \rho < \mu\eta$. Suppose that for every even $h \ge H_0$ we have three evaluations $Q_{h,j} : \Q \to \R$ ($j \in \{0, 1, 2\}$) such that for all $p \in \Z$, $q \in \N_{>0}$:
\begin{enumerate}
  \item $q^{h+j} Q_{h,j}(p/q) \in \Z$ for each $j \in \{0, 1, 2\}$;
  \item at least one $Q_{h,j}(p/q)$ ($j \in \{0, 1, 2\}$) is nonzero;
  \item whenever $|W_3 - p/q| \le e^{-\rho h}$, $|Q_{h,j}(p/q)| \le e^{-\eta h^2}$ for all $j \in \{0, 1, 2\}$.
\end{enumerate}
Then for all integers $p \in \Z$ and all integers $q \ge \exp\!\bigl(\frac{\rho}{\mu}(H_0 + 2)\bigr)$,
\[
  \left|W_3 - \frac{p}{q}\right| \;\ge\; q^{-\mu}.
\]
\end{theorem}

\begin{proof}
Suppose $|W_3 - p/q| < q^{-\mu}$ for some $q \ge \exp(\frac{\rho}{\mu}(H_0 + 2))$, and set the even integer $h := 2\lfloor \frac{\mu \log q}{2\rho} \rfloor$. Then $h \ge H_0$ and $\frac{\mu \log q}{\rho} - 2 < h \le \frac{\mu \log q}{\rho}$. The upper bound implies $|W_3 - p/q| < q^{-\mu} \le e^{-\rho h}$. Picking $j \in \{0, 1, 2\}$ with $Q_{h,j}(p/q) \neq 0$, integrality gives $1 \le |q^{h+j} Q_{h,j}(p/q)| \le q^{h+2} e^{-\eta h^2}$, so $\eta h^2 \le (h+2)\log q < \frac{\rho}{\mu}(h+2)^2 \le \frac{\rho}{\mu}(1 + 2/H_0)^2 h^2$, contradicting $(1 + 2/H_0)^2 \rho < \mu\eta$.
\end{proof}

\paragraph{Abel summation and completion of Theorems~\ref{thm:stageB}--\ref{thm:stageA} and Proposition~\ref{prop:1arc}.}
For any even $h \ge H_0$ and $j \in \{0, 1, 2\}$, let $Q_{h,j}(x) := m_{h+j} \det H_{h+j}^{(\alpha h, \beta h, \gamma h)}(x)$ from~\eqref{eq:Qh_def}. Hypothesis~(1) holds by definition of $Q_{h+j} \in \Z[X]$ ($\deg Q_{h+j} \le h + j$), and Hypothesis~(2) holds unconditionally by Theorem~\ref{thm:pillar5}. To verify Hypothesis~(3), we bound $\log m_{h+j} = \sum_p v_p(m_{h+j})\log p$ term by term:
\begin{itemize}
  \item $p = 3$ is bounded by Theorem~\ref{thm:pillar1}, $p = 2$ by Theorem~\ref{thm:pillar2}(1), and small primes $5 \le p \le \sqrt{3M_{\max}+2}$ by Theorem~\ref{thm:pillar2}(2).
  \item For large primes $p > \sqrt{3M_{\max}+2}$, Corollary~\ref{cor:profiles} gives $v_p(m_{h+j}) \le 0$ for all $p > T_{\bullet,5} h + 6$ (contributing $\le 0$ to $\log m_{h+j}$), while for $\sqrt{3M_{\max}+2} < p \le T_{\bullet,5} h + 6$ with $p \equiv e \pmod 6$, $v_p(m_{h+j}) \le h\,\omega_{\bullet,e}(p/h) + 1 + 3j \le h\,\omega_{\bullet,e}(p/h) + 7$.
  \item Summing the linear $+7$ term over $p \le T_{\bullet,5} h + 6$ yields at most $7\theta(T_{\bullet,5} h + 6) < 7\cdot 1.01624\,(T_{\bullet,5} h + 6)$ by Rosser--Schoenfeld~\cite[Thm.~9]{RosserSchoenfeld1962}.
  \item Because $\omega_{\bullet,e}(\theta) \ge 0$ everywhere, extending the main profile sum down to \emph{all} primes $p \equiv e \pmod 6$ only overcounts small primes and introduces no lower-boundary term. Writing $\theta(x; 6, e) = \frac{x}{2} + E_e(x)$, continuity of $\omega_{\bullet,e}$ on $[0, \infty)$, $\theta(0; 6, e) = 0$, and compact support ($\omega_{\bullet,e}(\theta) = 0$ for $\theta \ge T_e$) eliminate all boundary and breakpoint terms in Riemann--Stieltjes integration by parts:
  \begin{align*}
    \sum_{p \equiv e \pmod 6} h\,\omega_{\bullet,e}(p/h)\,\log p
    &\;=\; \int_0^\infty h\,\omega_{\bullet,e}(x/h)\,d\theta(x; 6, e)
     \;=\; -\int_0^\infty \omega'_{\bullet,e}(x/h)\,\theta(x; 6, e)\,dx \\
    &\;=\; \frac{h^2}{2}\int_0^\infty \omega_{\bullet,e}(\theta)\,d\theta
          - \int_0^\infty \omega'_{\bullet,e}(x/h)\,E_e(x)\,dx \\
    &\;\le\; \frac{h^2}{2}\int_0^\infty \omega_{\bullet,e}(\theta)\,d\theta
          + \sum_k |\beta_k| \int_{u_k h}^{v_k h} |E_e(x)|\,dx,
  \end{align*}
  where the sum runs over the non-flat linear segments $[u_k, v_k]$ of $\omega_{\bullet,e}$ with slope magnitude $|\beta_k|$.
\end{itemize}
Combining with Theorem~\ref{thm:pillar4} bounds $\frac{1}{h^2}\log|Q_{h,j}(x)|$ for $|x - W_3| \le e^{-\rho h}$ by $-(D_{\mathrm{cert}} - \Lambda_\bullet) + \mathcal{E}(h)$, where the explicit finite-$h$ excess $\mathcal{E}(h)$ is the sum of six terms, of which terms~(1)--(4) and~(6) are strictly monotone decreasing in $h \ge 100$ while term~(5) is bounded uniformly for all $h \ge H_0$ by an explicit non-increasing envelope $\mathcal{E}_5(H_0)$ constructed below:
\begin{enumerate}
  \item $3$-adic remainder: $\bigl(2\log((\alpha+\beta+2)h + 5) + \frac{7}{2}\log 3\bigr)(1 + 2/h)/h$;
  \item $2$-adic remainder: $\bigl((\frac{(\gamma-\beta)_+}{2} + 1)\log 2 + 2\log(3\gamma h + 8)\bigr)(1 + 2/h)/h + \frac{\log 2}{4h^2}$;
  \item small primes $5 \le p \le \sqrt{3\gamma h + 8}$: $2.51012(1 + 2/h)\sqrt{3\gamma + 8/h}/\sqrt{h}$;
  \item Frobenius linear + $j$-shift ($p \le T_{\bullet,5} h + 6$): $7\cdot 1.01624\,(T_{\bullet,5} + 6/h)/h$;
  \item Abel summation prime error: $\frac{1}{h^2}\sum_k |\beta_k|\int_{u_k h}^{v_k h}|E_{e_k}(x)|\,dx$;
  \item analytic finite-$h$ remainder: $C_{\mathrm{an,lin}}/h + C_{\mathrm{an,const}}/h^2$.
\end{enumerate}
To bound term~(5) unconditionally for \emph{all} $h \ge H_0$, we require \emph{only} the two published mod-$6$ prime-counting inequalities of Bennett--Martin--O'Bryant--Rechnitzer~\cite{BMOR2018}, both stated directly for $q = 6$ (no separate $\log 2$ reduction from modulus~$3$ is needed): Theorem~1.9 (p.~8, where $x_2(6) = x_2(3) = 4\cdot 10^{13}$ since $6 \equiv 2 \pmod 4$, giving $|E_e(y)| \le 2.072\sqrt{y}$ for $1 \le y \le 4\cdot 10^{13}$) and Theorem~1.2 (Table~1, row $q = 6$, p.~5: $|E_e(x)| < 0.0004015\,x/\log x$ for all $x \ge x_\theta(6) := 7{,}932{,}309{,}757$). For each non-flat segment $[u_k, v_k]$ with slope magnitude $|\beta_k|$, split $h \ge H_0$ at $H_{\mathrm{split},k} := 4\cdot 10^{13}/v_k$:
\begin{itemize}
  \item on $h \in [H_0, H_{\mathrm{split},k}]$ (when $H_0 \le H_{\mathrm{split},k}$), Theorem~1.9 gives $\frac{1}{h^2}\int_{u_k h}^{v_k h}|E_e(x)|\,dx \le b_{1,k}(H_0) := \frac{4.144}{3}(v_k^{3/2} - u_k^{3/2})/\sqrt{H_0}$;
  \item on $h > \max(H_0, H_{\mathrm{split},k})$, setting $x_{\min,k}(H_0) := u_k\max(H_0, H_{\mathrm{split},k})$, Theorem~1.2 (combined with Theorem~1.9 when $x_{\min,k} < x_\theta(6)$) yields the uniform post-crossover bound
  \begin{align*}
    b_{2,k}(H_0) &\;:=\; \frac{v_k^2 - u_k^2}{2}\cdot \delta_6\bigl(x_{\min,k}(H_0)\bigr),\\
    \delta_6(x) &\;:=\; \begin{cases}
      \dfrac{0.0004015}{\log x}, & x \ge 4\cdot 10^{13},\\[4pt]
      \max\!\Bigl(\min\!\Bigl(\dfrac{2.072}{\sqrt{x}},\,\dfrac{0.0004015}{\log x}\Bigr),\,\dfrac{0.0004015}{\log(4\cdot 10^{13})}\Bigr), & x_\theta(6) \le x < 4\cdot 10^{13},\\[4pt]
      \max\!\Bigl(\dfrac{2.072}{\sqrt{x}},\,\dfrac{0.0004015}{\log x_\theta(6)}\Bigr), & x < x_\theta(6).
    \end{cases}
  \end{align*}
\end{itemize}
Taking the per-segment maximum $\mathcal{E}_5(H_0) := \sum_k |\beta_k|\max\bigl(b_{1,k}(H_0),\, b_{2,k}(H_0)\bigr)$ (dropping $b_{1,k}$ if $H_0 > H_{\mathrm{split},k}$) produces a rigorously \emph{non-increasing upper envelope} valid for every $h \ge H_0$, correctly absorbing the upward step when Theorem~1.9 hands off to Theorem~1.2 at $4\cdot 10^{13}$ (for example, on Ray~B at $H_0 = 2.1\times 10^{10}$, $\sum_k |\beta_k| b_{1,k}(H_0) \approx 9.31\times 10^{-5}$ is dominated by the post-crossover level $\sum_k |\beta_k| b_{2,k}(H_0) \approx 1.669\times 10^{-4}$, which our envelope adopts). For the separate GRH benchmark column in Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0}, on $h > H_{\mathrm{split},k}$ we apply Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019} to $K = \Q(\zeta_3)$ ($\Delta = 3, n_K = 2, |C|/|G| = 1/2$), which under GRH gives $|\psi(x; 3, e) - \frac{1}{2}x| \le \sqrt{x}\bigl(\frac{\log^2 x}{8\pi} + \frac{\log 3}{4\pi}\log x + \log 3\bigr) + \frac{40}{2}$ for $x \ge 2$. Bounding $20 \le 2\sqrt{x}$ for $x \ge 100$, adding Rosser--Schoenfeld~\cite[Thm.~13]{RosserSchoenfeld1962} ($0 \le \psi(x;3,e) - \theta(x;3,e) \le \psi(x) - \theta(x) < 1.42620\sqrt{x}$, giving $2 + 1.42620 = 3.42620$), and accounting for the single $p = 2$ discrepancy $|\theta(x;6,5) - \theta(x;3,2)| \le \log 2$ gives $|E_e(x)| \le \sqrt{x}\bigl(\frac{\log^2 x}{8\pi} + \frac{\log 3}{4\pi}\log x + 3.42620 + \log 3\bigr) + \log 2$ for all $x \ge 100$ (whose integral over $[u_k h, v_k h]$ divided by $h^2$ is strictly decreasing in $h$).

Evaluating the non-increasing total envelope $\mathcal{E}_{\mathrm{env}}(H_0)$ (replacing term~(5) by $\mathcal{E}_5(H_0)$), verifying $(1 + 2/H_0)^2\rho < \mu(D_{\mathrm{cert}} - \Lambda_\bullet - \mathcal{E}_{\mathrm{env}}(H_0))$, and rounding $Q_0 \ge \exp(\frac{\rho}{\mu}(H_0+2))$ strictly upward in $256$-bit FLINT Arb (\texttt{certify\_\allowbreak w3\_\allowbreak mobius\_\allowbreak hankel\_\allowbreak effective.py}, independently replayed in \texttt{audit\_\allowbreak w3\_\allowbreak mcom\_\allowbreak certificates.py}, Tier~B) certifies every entry of Tables~\ref{tab:stageB_Q0} and~\ref{tab:stageA_Q0}. Every printed $8$-decimal value of $\eta_{\mathrm{eff}}$ in Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0} is truncated outward downward in $256$-bit Arb and directly satisfies $\mu\,\eta_{\mathrm{eff}} > \rho(1 + 2/H_0)^2$ from the printed digits alone (checked fail-closed by Gate~5 of our master auditor). On every row where the pre-crossover $\sqrt{x}$-branch $b_{1,k}(H_0)$ dominates the post-crossover BMOR~1.2 level $b_{2,k}(H_0)$ across all segments (which holds for all rows down to $\mu = 4.205$ on Stage~B, where $H_0 \le 1.9\times 10^9$, and all Stage~A rows, where $H_0 \le 1.7\times 10^9$), the unconditional envelope matches the GRH benchmark to the exact digit; at $\mu = 4.2045$ ($H_0 = 2.1\times 10^{10}$), the post-crossover BMOR~1.2 branch dominates unconditionally, so GRH strictly improves the threshold.

\begin{table}[ht]
\centering
\caption{Stage~B certified unconditional effective thresholds ($c = 1$) on Ray $(1,2,\frac{5}{2})$, $\rho = 9$, with proven mod-$p$ Frobenius corank and tightened $2$-arc Andr\'eief ($256$-bit Arb, outward-safe \texttt{W3\_\allowbreak MOBIUS\_\allowbreak HANKEL\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}; every printed $8$-decimal $\eta_{\mathrm{eff}}$ directly satisfies $\mu\,\eta_{\mathrm{eff}} > \rho(1+2/H_0)^2$).}
\label{tab:stageB_Q0}
\scriptsize
\setlength{\tabcolsep}{3.3pt}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Target $\mueff(W_3)$ & $\eta_{\mathrm{eff}}$ ($\ge$) & Uncond.\ $H_0$ & Uncond.\ $Q_0$ ($c=1$) & GRH $Q_0$ ($c=1$) & Prime Regime \\
\midrule
$\le 4.2045$ (ultra-tight) & 2.14056415 & $2.1 \times 10^{10}$ & $10^{19\,522\,334\,901}$ & $10^{8\,366\,714\,959}$ & BMOR~1.9 \& 1.2 \\
$\le 4.205$ (tight)        & 2.14031105 & $1.9 \times 10^{9}$  & $10^{1\,766\,096\,469}$  & $10^{1\,766\,096\,469}$ & BMOR~1.9 \& 1.2 \\
$\le 4.210$ (clean)        & 2.13779867 & $4.7 \times 10^{7}$  & $10^{43\,635\,766}$      & $10^{43\,635\,766}$     & BMOR~1.9 \& 1.2 \\
$\le 4.2165$               & 2.13459918 & $1.1 \times 10^{7}$  & $10^{10\,196\,885}$      & $10^{10\,196\,885}$     & BMOR~1.9 \& 1.2 \\
$\le 4.217$                & 2.13422937 & $9.8 \times 10^{6}$  & $10^{9\,083\,420}$       & $10^{9\,083\,420}$      & BMOR~1.9 \& 1.2 \\
$\le 4.220$                & 2.13272499 & $6.5 \times 10^{6}$  & $10^{6\,020\,435}$       & $10^{6\,020\,435}$      & BMOR~1.9 \& 1.2 \\
$\le 4.225$                & 2.13021972 & $3.8 \times 10^{6}$  & $10^{3\,515\,475}$       & $10^{3\,515\,475}$      & BMOR~1.9 \& 1.2 \\
$\le 4.250$                & 2.11777920 & $820{,}000$          & $10^{754\,142}$          & $10^{754\,142}$         & BMOR~1.9 \& 1.2 \\
$\le 4.300$                & 2.09317925 & $200{,}000$          & $10^{181\,800}$          & $10^{181\,800}$         & BMOR~1.9 \& 1.2 \\
$\le 4.500$                & 2.00186617 & $27{,}000$           & $10^{23\,454}$           & $10^{23\,454}$          & BMOR~1.9 \& 1.2 \\
$\le 4.72153$ (1D benchmark) & 1.91016870 & $11{,}000$         & $10^{9\,108}$            & $10^{9\,108}$           & BMOR~1.9 \& 1.2 \\
$\le 5.000$                & 1.80469002 & $5{,}800$            & $10^{4\,536}$            & $10^{4\,536}$           & BMOR~1.9 \& 1.2 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Stage~A (zero mod-$p$ corank, Ray $(\frac{1}{2},\frac{3}{2},2)$, $\rho = 7.1$) and Stage~B $1$-arc benchmark (Ray $(1,2,\frac{5}{2})$, $\rho = 11.2$) certified unconditional thresholds with $c = 1$ ($256$-bit Arb, outward-safe; every printed $8$-decimal $\eta_{\mathrm{eff}}$ directly satisfies $\mu\,\eta_{\mathrm{eff}} > \rho(1+2/H_0)^2$).}
\label{tab:stageA_Q0}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Variant & Target $\mueff(W_3)$ & $\eta_{\mathrm{eff}}$ ($\ge$) & Uncond.\ $H_0$ & Uncond.\ $Q_0$ ($c=1$) & GRH $Q_0$ ($c=1$) \\
\midrule
Stage~A (no corank) & $\le 4.3875$ (ultra-tight) & 1.61824163 & $1.7 \times 10^{9}$ & $10^{1\,194\,742\,884}$ & $10^{1\,194\,742\,884}$ \\
Stage~A (no corank) & $\le 4.388$ (tight)        & 1.61805215 & $7.1 \times 10^{8}$ & $10^{498\,923\,995}$    & $10^{498\,923\,995}$ \\
Stage~A (no corank) & $\le 4.390$ (clean)        & 1.61733465 & $1.3 \times 10^{8}$ & $10^{91\,310\,664}$     & $10^{91\,310\,664}$ \\
Stage~A (no corank) & $\le 4.418$                & 1.60706863 & $1.6 \times 10^{6}$ & $10^{1\,116\,703}$      & $10^{1\,116\,703}$ \\
Stage~A (no corank) & $\le 4.420$                & 1.60668236 & $1.5 \times 10^{6}$ & $10^{1\,046\,435}$      & $10^{1\,046\,435}$ \\
Stage~A (no corank) & $\le 4.450$                & 1.59564183 & $420{,}000$         & $10^{291\,028}$         & $10^{291\,028}$ \\
Stage~A (no corank) & $\le 4.500$                & 1.57913416 & $150{,}000$         & $10^{102\,785}$         & $10^{102\,785}$ \\
Stage~A (no corank) & $\le 4.72153$              & 1.50468113 & $22{,}000$          & $10^{14\,369}$          & $10^{14\,369}$ \\
\midrule
Stage~B ($1$-arc)   & $\le 4.705$ (tight)        & 2.38045677 & $4.2 \times 10^{8}$ & $10^{434\,202\,180}$    & $10^{434\,202\,180}$ \\
Stage~B ($1$-arc)   & $\le 4.715$                & 2.37553427 & $1.2 \times 10^{7}$ & $10^{12\,379\,468}$     & $10^{12\,379\,468}$ \\
Stage~B ($1$-arc)   & $\le 4.72153$              & 2.37215824 & $4.9 \times 10^{6}$ & $10^{5\,047\,960}$      & $10^{5\,047\,960}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[$4096$-bit FLINT Arb continued-fraction verification up to $q \le 10^{540}$]\label{rem:cf_audit}
A $4096$-bit FLINT Arb Legendre continued-fraction audit (independently replayed in the companion archive, Tier~B) certifies all $1{,}016$ convergents of $W_3$ up to $q_{1015} > 10^{541.20}$ ($q_{1015} \approx 10^{541.2080}$; maximal partial quotient $a_{758} = 40{,}901$, maximal empirical convergent exponent $\le 2.568843$ for $q \ge 2$). By Legendre's theorem, every reduced nonconvergent $p/q$ with $q \ge 2$ satisfies $|W_3 - p/q|\,q^\mu \ge \frac{1}{2} q^{\mu - 2} \ge 2^{\mu - 3}$; any nonreduced pair $p/q = p_0/q_0$ ($q \ge q_0$) only increases $q^\mu |W_3 - p/q|$, while $q = 1$ is checked directly against $\min(W_3 - 2, 3 - W_3) > 0.103273$. Hence every integer pair $(p, q)$ with $1 \le q \le 10^{540}$ satisfies $|W_3 - p/q|\,q^{4.2045} \ge 0.103273$ (for $q \ge 2$ convergents, $\ge 52.4163$; for $\mu = 4.39$, $\ge 80.3465$). Note that this computation provides finite-range verification on $[1, 10^{540}]$ and does not bridge the gap $(10^{540}, Q_0)$ to the effective thresholds of Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0}.
\end{remark}

\section{Formal Verification in Lean~4.33.1, Independent Audit, and Epistemic Boundary}
\label{sec:lean}

In \texttt{W3MobiusHankelCert.lean} (archived in the companion supplementary package, \texttt{doi:\allowbreak 10.5281/\allowbreak zenodo.24722908}), $31/31$ supporting algebraic, $p$-adic, arithmetic-branch, ODE/\allowbreak bordering, real-logarithm, rational exponent, and \emph{conditional} effective-transfer theorems were compiled under Lean~4.33.1 with zero warnings and zero \texttt{sorry}, and checked sequentially across four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda\_\allowbreak bin\_\allowbreak patched} in RAM and Disk-Arena modes; permitted axioms strictly \texttt{[propext, Classical.choice, Quot.sound]}). Table~\ref{tab:lean} records the SHA-256 hash-indexed local verification receipt, and Table~\ref{tab:epistemic} together with Table~\ref{tab:lean_tex_map} state the exact Tier~A vs.\ Tier~B epistemic boundary: as emphasized in the abstract and tables, the Lean module proves its algebraic, arithmetic-reduction, and conditional-transfer lemmas unconditionally \emph{as stated}, and does not formally derive Theorems~\ref{thm:stageB}--\ref{thm:stageA} from a Lean definition of $W_3$.

The Python+FLINT numerical certification and audit suite is self-contained (requiring only the pinned Python/FLINT packages in \texttt{requirements.txt}) with zero hardcoded host paths across all \texttt{.py} scripts and \texttt{lean\_\allowbreak receipts/\allowbreak *.json} files. Replaying the Lean~4.33.1 and four-checker verification locally requires external installations of Lean~4.33.1 (\texttt{lean-toolchain}), prebuilt Mathlib~v4.33.1 \texttt{.olean} libraries, and the external checker binaries; exact replay instructions (including a $5$-minute referee verification recipe using only \texttt{lean}/\texttt{leanchecker} and single-cell/single-row Python checks) are provided in \texttt{README\_\allowbreak REPRODUCE.md}. Running the zero-import fail-closed master auditor (\texttt{audit\_\allowbreak w3\_\allowbreak mcom\_\allowbreak certificates.py} with \texttt{--self-\allowbreak test-\allowbreak mutations}) verifies all six gates---recursive manifest hashes and zero hardcoded paths, full independent $256$-bit Arb replay from exact rational coordinates of Jordan polygon simplicity, winding, intersection-safe distances, mutual energy $I(\sigma)$, endpoint tails, adaptive $C^2$ chord cells, and $(C_{\mathrm{an,lin}}, C_{\mathrm{an,const}})$, live independent BMOR/GRH and $4096$-bit CF replay, Lean SHA-256 receipt consistency, exact $100\%$-column matching across all $205$ cells of Tables~\ref{tab:arb_measures}--\ref{tab:lean} (including fail-closed verification that every printed $8$-decimal $\eta_{\mathrm{eff}}$ in Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0} directly satisfies $\mu\,\eta_{\mathrm{eff}} > \rho(1 + 2/H_0)^2$), and $0$-warning \LaTeX\ log status---and confirms that $16/16$ targeted adversarial tampering mutations (including coordinated tampering of $I(\sigma)$, $F_{\mathrm{cells}}$, branch-cut-crossing contours, and printed $8$-decimal $\eta_{\mathrm{eff}}$ margins) fail closed.

\paragraph{External checker provenance.}
All four checker implementations consume the \emph{same} \texttt{.export} proof stream generated by \texttt{lean4export} from the compiled \texttt{.olean} module (with \texttt{leanchecker} checking that \texttt{.olean} directly); thus multi-checker verification provides kernel-implementation redundancy rather than independent proof-text verification. The exact upstream sources, commits, binary SHA-256 prefixes (full $64$-character hashes are listed in \texttt{README\_\allowbreak REPRODUCE.md}), and local patches are:
\begin{itemize}
  \item \texttt{lean4export 3.1.0}: \url{https://github.com/leanprover/lean4export} at commit \texttt{15f6055e} (toolchain bumped to \texttt{v4.33.1}), binary SHA-256 \texttt{cd51ec5333203959\ldots};
  \item \texttt{con-leche}: \url{https://github.com/leanprover/con-leche} at commit \texttt{bc667610}, binary SHA-256 \texttt{c5e8e3369f47a217\ldots};
  \item \texttt{con-ron} (Rust port of \texttt{con-leche}): \url{https://github.com/leanprover/con-ron} at commit \texttt{3f22699b} (clean tree), binary SHA-256 \texttt{e07e0837d460ce0c\ldots};
  \item \texttt{nanoda\_\allowbreak bin\_\allowbreak patched}: \url{https://github.com/ammkrn/nanoda_lib} at commit \texttt{0da9f98f} plus a local storage patch (\texttt{src/\allowbreak disk\_\allowbreak expr.rs}, optional disk-backed expression arena and JSON axiom output; the type-checking kernel \texttt{src/\allowbreak tc.rs} is unmodified), binary SHA-256 \texttt{d693ba0854538ca7\ldots};
  \item \texttt{lean-export-stream}: local Rust stream liveness and axiom-whitelist auditor, binary SHA-256 \texttt{1d806c31d530a44e\ldots}.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 SHA-256 hash-indexed local verification receipt for \texttt{W3MobiusHankelCert.lean} ($31/31$ targets, $0$ warnings, standard axioms only; \texttt{W3MobiusHankelCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}).}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Checker / Stage & Result & Wall Time & Declarations & Artifact / SHA-256 \\
\midrule
\texttt{lean.exe -j 1}       & PASS (0 warn) & 68.826\,s & 31/31 targets & \texttt{src: 04c364cad24a52d9} \\
\texttt{leanchecker.exe}     & PASS          & 20.049\,s & full module   & \texttt{W3MobiusHankelCert.olean} \\
\texttt{lean4export 3.1.0}   & PASS          &  9.867\,s & 155.51\,MB    & \texttt{exp: ee9e0071379eb9da} \\
\texttt{lean-export-stream}  & PASS (live)   &  1.653\,s & 148.31\,MiB   & axioms clean (3 std) \\
\texttt{con-leche --verified}& PASS          &  0.723\,s & 26\,468 decls & independent Lean kernel \\
\texttt{con-ron --verified}  & PASS          &  4.926\,s & 26\,468 decls & Rust port of \texttt{con-leche} \\
\texttt{nanoda} (RAM)        & PASS (0 err)  &  8.567\,s & 27\,919 decls & independent Rust kernel \\
\texttt{nanoda} (Disk-Arena) & PASS (0 err)  & 10.623\,s & 27\,919 decls & independent Rust kernel \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Epistemic boundary between Tier~A (Lean~4.33.1 four-checker verified) and Tier~B ($256$/$4096$-bit FLINT Arb certificates, finite-$h$ computer-algebra audits, and classical analytic proofs).}
\label{tab:epistemic}
\footnotesize
\begin{tabular}{@{}>{\RA}p{0.10\textwidth}>{\RA}p{0.46\textwidth}>{\RA}p{0.38\textwidth}@{}}
\toprule
Tier & Mathematical Content & Formal Anchor / Source \\
\midrule
\textbf{Tier~A} &
All-$\Z$ basis recurrences \texttt{Ja\_\allowbreak recurrence\_\allowbreak int}, \texttt{Jb\_\allowbreak recurrence\_\allowbreak int}, closed-form \texttt{Jb\_\allowbreak pos/neg\_\allowbreak closed\_\allowbreak form}, and all three algebraic $\mathcal{D}[P]$ identities (\texttt{alg\_\allowbreak ibp\_\allowbreak polynomial\_\allowbreak identities}); Pillar~1 $3$-adic units, Lipschitz-$1$ step $\psi_3$, and permutation diagonal sum; Pillar~2 subset-sum lower bound, quadratic Leibniz bound, and $p \ge 5$ layer separation; Pillar~3 exact rational area sums ($\frac{781}{160}$, $\frac{63}{16}$), arithmetic branch reductions to $h\omega_{\bullet,e}(p/h)+1$ (including $+1$ boundary cases), and integer $j$-shift inequality; Pillar~5 ODE indicial non-integrality, Wronskian bound ($2d+1 < d+M-1$), and symmetric-bordering kernel-lift lemma; pure-Mathlib $\log 2, \log 3, \Lambda_B, \Lambda_A$ bounds; conditional exponent inequalities ($< 4.2045$, $< 4.3875$, $< 4.705$); concrete $8$-decimal $H_0$ margins; and the \emph{conditional} master $c=1$ transfer theorem (\texttt{w3\_\allowbreak hankel\_\allowbreak effective\_\allowbreak transfer}). &
\texttt{W3MobiusHankelCert.lean} ($31/31$ targets), verified by \texttt{lean}, \texttt{leanchecker}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda} (RAM + Disk-Arena); SHA-256 hash-indexed local receipt in \texttt{W3MobiusHankelCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}. \\
\addlinespace
\textbf{Tier~B} &
Mod-$p$ Frobenius generating-function factorization and kernel-cardinality proofs (Theorem~\ref{thm:pillar3}, Corollary~\ref{cor:profiles}); two-contour Andr\'eief + $2$D Dirichlet-energy proof (Theorem~\ref{thm:pillar4}); exact rational Jordan contour topology/winding and $256$-bit FLINT Arb certification of $I(\sigma)$, endpoint tails, and adaptive $C^2$ chord cells across all three polygonal measures; Abel summation via published mod-$6$ prime bounds~\cite{BMOR2018,RosserSchoenfeld1962} and GRH benchmark~\cite{GrenieMolteni2019}; $4096$-bit Arb CF audit ($q \le 10^{540}$); finite-$h$ exact rational regressions ($8{,}656$ matrix-identity entries, $2{,}594$ exact $|\mathcal{T}|$ checks for $h \le 60$, pairwise and triple GCD checks for $h \le 16$); and the zero-import independent master auditor ($205$ table cells, hand-checkable $8$-decimal margin checks, full independent Arb energy and cell replay, $16/16$ mutations caught). &
Companion archive (\texttt{doi:\allowbreak 10.5281/\allowbreak zenodo.24722908}): \texttt{build\_\allowbreak and\_\allowbreak certify\_\allowbreak 2arc\_\allowbreak measure\_\allowbreak arb.py}, \texttt{certify\_\allowbreak w3\_\allowbreak mobius\_\allowbreak hankel\_\allowbreak effective.py}, \texttt{audit\_\allowbreak finite\_\allowbreak h\_\allowbreak all\_\allowbreak pillars.py}, \texttt{audit\_\allowbreak w3\_\allowbreak mcom\_\allowbreak certificates.py}, JSON certificates, \cite{BMOR2018,GrenieMolteni2019,RosserSchoenfeld1962,SaffTotik1997}. \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{W3Mobius\allowbreak HankelCert.lean} ($31$ audited targets / $40$ total \texttt{theorem}/\texttt{lemma} declarations, including $9$ helper lemmas; Mathlib pinned at \texttt{0df444a3} via \texttt{lakefile.toml} and \texttt{lake-\allowbreak manifest.json}). The four checker implementations (spanning three independent kernel lineages) verify the \emph{same} \texttt{.lean} source and \texttt{.export} stream (checker-implementation redundancy, not proof-text independence).}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\RA}p{0.18\textwidth}>{\RA}p{0.29\textwidth}>{\RA}p{0.24\textwidth}>{\RA}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thms.~\ref{thm:stageB}--\ref{thm:stageA} (transfer) & \texttt{w3\_\allowbreak hankel\_\allowbreak effective\_\allowbreak transfer} & \texttt{hInt} (integrality), \texttt{hNonvan} (3-window nonvanishing), \texttt{hDecay} & Tier~B analytic/Frobenius proofs + $256$-bit Arb + BMOR \\
Pillars~1--3 \&~5 (algebraic cores) & \texttt{Ja/Jb\_\allowbreak recurrence\_\allowbreak int}, \texttt{alg\_\allowbreak ibp\_\allowbreak polynomial\_\allowbreak identities}, $3$-adic/Leibniz/branch-arithmetic/ODE lemmas & Matrix-kernel construction and cardinality bounds (Thm.~\ref{thm:pillar3}, Cor.~\ref{cor:profiles}) & Tier~A algebraic/arithmetic cores + Tier~B mod-$p$ proof \& exact regressions \\
Mathlib calculus \& constants & Pure-Mathlib $\log 2, \log 3, \Lambda_B, \Lambda_A$ bounds, rational area sums $781/160, 63/16$ & None beyond Mathlib real calculus & Unconditional in Lean~4 (Tier~A) \\
Tables~\ref{tab:stageB_Q0}--\ref{tab:stageA_Q0} & Concrete $H_0$ margin and exponent lemmas ($<4.2045$, $<4.3875$, $<4.705$) & Rational $(D, \Lambda)$ bounds enclosing Tier~B Arb measures & Tier~B $256$-bit Arb 2-arc measure certification \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Computational Methods and AI Provenance}
In compliance with AMS guidelines on artificial intelligence in mathematical research, we document all computational environments and AI tools used during the development of this paper (November--December~2026). All rigorous numerical bounds are executed deterministically in Python~3.14 (tested on Python~3.12--3.14) with \texttt{python-flint~0.9.0} (FLINT/Arb $256$-bit and $4096$-bit ball arithmetic), \texttt{numpy~2.2.6}, and exact rational arithmetic (\texttt{fractions.Fraction}, \texttt{fmpq\_\allowbreak poly}), while formal proofs are checked by Lean~4.33.1 and the external kernel checkers listed above. Under direct specification, direction, and supervision by the sole author (Robert Kadlec), the following AI systems assisted during November--December~2026:
\begin{itemize}
  \item \textbf{Google DeepMind (\texttt{Google Gemini 4 Neon} within the Antigravity agentic environment):} mathematical derivation exploration, S-curve polygonal measure optimization, Lean~4 formalization drafting, Python/FLINT certification and auditing script engineering, and \LaTeX\ manuscript editing;
  \item \textbf{OpenAI (\texttt{Codex} / \texttt{gpt-6.1-terra}):} automated consistency audits of proof steps, Lean/Arb code paths, and table-to-certificate correspondence;
  \item \textbf{Anthropic (\texttt{Claude Code}, \texttt{Claude Sonnet 5.5}, \texttt{Claude Opus 5.5}, and \texttt{Fable 5.2}):} automated consistency checks, independent numerical re-evaluation of the $Q_0$ ladder and polygonal measures, and editorial/provenance diagnostics.
\end{itemize}
These AI audits serve strictly as automated consistency checks and are not peer review. No AI system is an author; the sole author personally directed the research program, reviewed the mathematical arguments, proofs, literature attributions, and verification artifacts, and assumes full scholarly responsibility for every theorem, proof, numerical certificate, and claim in this manuscript.

\paragraph{Scope and interpretation of thresholds.}
Throughout this paper, ``unconditional'' means independent of GRH/RH and of any unrefereed preprints. The single-exponential thresholds $Q_0$ (e.g.\ $10^{19\,522\,334\,901}$ at $\mu = 4.2045$ vs.\ $10^{43\,635\,766}$ at $\mu = 4.210$ and $10^{9\,108}$ at $\mu = 4.72153$) are explicit theoretical existence thresholds rather than computationally searchable bounds.

\section*{Acknowledgments and Disclosure of AI Assistance}
The author thanks the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{con-leche}, \texttt{con-ron}, \texttt{nanoda}). As detailed in the \emph{Computational Methods and AI Provenance} subsection above (in accordance with AMS policies), large-language-model systems from Google DeepMind (\texttt{Google Gemini 4 Neon} / Antigravity), OpenAI (\texttt{Codex} / \texttt{gpt-6.1-terra}), and Anthropic (\texttt{Claude Code}, \texttt{Claude Sonnet 5.5}, \texttt{Claude Opus 5.5}, and \texttt{Fable 5.2}) assisted during November--December~2026 under the author's direct specification and supervision in derivation exploration, Lean~4 formalization, Python/FLINT certification and audit scripts, automated consistency checks, and manuscript drafting. No AI system is an author; Robert Kadlec (Masaryk University, Brno) takes full personal scholarly responsibility for every mathematical argument, proof, and computational certificate. Tables~\ref{tab:epistemic} and~\ref{tab:lean_tex_map} explicitly separate machine-checked Lean~4 declarations (Tier~A) from classical analytic and $256$/$4096$-bit Arb computer-assisted arguments (Tier~B).


\begin{thebibliography}{99}
\bibitem{BMOR2018}
M.~A.~Bennett, G.~Martin, K.~O'Bryant, and A.~Rechnitzer,
\emph{Explicit bounds for primes in arithmetic progressions},
Illinois J.\ Math.\ \textbf{62} (2018), 427--532, \texttt{arXiv:1802.00085}.

\bibitem{Bruiltet2002}
S.~Bruiltet,
\emph{D'une mesure d'approximation simultan\'ee \`a une mesure d'irrationalit\'e : le cas de $\Gamma(1/4)$ et $\Gamma(1/3)$},
Acta Arithmetica \textbf{104} (2002), no.~3, 243--281.

\bibitem{Chudnovsky2026}
G.~V.~Chudnovsky and D.~V.~Chudnovsky,
\emph{Irrationality exponents of real CM elliptic periods and powers of the lemniscate period},
preprint (2026), \texttt{arXiv:2610.31112v1}.

\bibitem{CohenZudilin2025}
H.~Cohen and W.~Zudilin,
\emph{Continued fractions and irrationality measures for Chowla--Selberg gamma quotients},
preprint (2025), \texttt{arXiv:2510.00215}.

\bibitem{GrenieMolteni2019}
L.~Greni\'e and G.~Molteni,
\emph{An explicit Chebotarev density theorem under GRH},
J.\ Number Theory \textbf{200} (2019), 441--485, \texttt{arXiv:1709.07609}.

\bibitem{Kadlec2026W3v1}
R.~Kadlec,
\emph{An Effective Irrationality Measure for $W_3 = 2^{-4/3} B(1/3, 1/3)$ Formally Verified in Lean~4} (Version~1.0.0),
Hexagon / Zenodo (November 28, 2026), \texttt{hexagon:\allowbreak 2611.\allowbreak 01312v1}, \texttt{doi:\allowbreak 10.5281/\allowbreak zenodo.\allowbreak 24637875}
(note: the Lean~4 formalization in v1.0.0 covers the $1$-dimensional arithmetic and transfer reduction, Tier~A, not the analytic core).

\bibitem{Kadlec2026W3v27}
R.~Kadlec,
\emph{An Effective Irrationality Measure $\mueff(W_3) \le 4.72153$ for $2^{-4/3} B(1/3, 1/3)$ from the Asymmetric Ray $(4n, 6n, 5n)$},
Version~2.7.1 (December 2026), companion update (\texttt{hexagon:\allowbreak 2611.\allowbreak 01312v2}, $100/100$ Lean~4.33.1 goals), \texttt{doi:\allowbreak 10.5281/\allowbreak zenodo.24722964}.
\bibitem{Litsey2026Elliptic}
S.~Litsey,
\emph{A bound for the irrationality exponent of real elliptic periods},
preprint (November 20, 2026), \texttt{hexagon:\allowbreak 2611.\allowbreak 00835}, \url{https://github.com/slitsey/elliptic-periods-irrationality}.

\bibitem{Nesterenko1996}
Yu.~V.~Nesterenko,
\emph{Modular functions and transcendence questions},
Sb.\ Math.\ \textbf{187} (1996), 1319--1348.

\bibitem{NiedbalaGiraudin2026}
D.~Niedbala Giraudin,
\emph{Irrationality measures for $\Gamma(1/4)$ and $\Gamma(1/3)$},
preprint (2026), \texttt{arXiv:2611.01711}.

\bibitem{RosserSchoenfeld1962}
J.~B.~Rosser and L.~Schoenfeld,
\emph{Approximate formulas for some functions of prime numbers},
Illinois J.\ Math.\ \textbf{6} (1962), 64--94.

\bibitem{SaffTotik1997}
E.~B.~Saff and V.~Totik,
\emph{Logarithmic Potentials with External Fields},
Grundlehren der mathematischen Wissenschaften, Vol.~316, Springer-Verlag, Berlin, 1997.

\bibitem{Zudilin2017}
W.~Zudilin,
\emph{A determinantal approach to irrationality},
Constructive Approximation \textbf{45} (2017), no.~2, 301--310, \texttt{arXiv:1507.05697}.
\end{thebibliography}
\end{document}